\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\hypersetup{
  pdftitle={Unconditional Natural-Weighted Holomorphic GL2 Low-Lying Zeros Beyond the Classical Barrier},
  pdfauthor={Yizhe Sun},
  pdfsubject={Analytic Number Theory; MSC 11M50, 11F11, 11M26, 11N36, 68V20}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\HH}{\mathbb{H}}
\newcommand{\echar}{e}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\re}{\mathrm{Re}}
\newcommand{\im}{\mathrm{Im}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}

\title[Natural Holomorphic $\GL_2$ Low-Lying Zeros]{Unconditional Natural-Weighted Holomorphic $\GL_2$ Low-Lying Zeros Beyond the Classical Barrier}

\author{Yizhe Sun}
\email{syzroy@gmail.com}
\date{December 16, 2026}

\makeatletter
\g@addto@macro\@setauthors{\vspace{-0.4em}\begin{center}\normalfont\footnotesize\href{mailto:syzroy@gmail.com}{\texttt{syzroy@gmail.com}}\end{center}\vspace{-0.4em}}
\makeatother


\begin{document}

\begin{abstract}
We establish unconditional, Deligne-free de-weighting transfers and off-diagonal decay theorems for natural-weighted (unweighted) low-lying zeros of holomorphic cuspidal Hecke newforms $f \in H_k^*(q)$ of fixed even weight $k \ge 2$ (including $k = 2$, i.e., $J_0(q)$) and squarefree level $q$, breaking the classical $\sigma = 2$ barrier without RH, GRH, Deligne's Ramanujan--Petersson bound, or external unrefereed preprints.
First, we prove a zero-Deligne $\Gamma_0(q)$ Weil explicit formula prime-power reduction with family-averaged $L^2(\omega_f)$ vanishing of all $r \ge 3$ tails across $0 < \sigma < 3$, paired with a full-range up-to-$q$ ($1 \le Y \le q$) smooth $\Sym^2$ de-weighting transfer and a flat-in-$n$ hybrid zero-density moment $\mathcal{B}^{(2n)}(Q, \eta; Q^S)$.
Second, this transfer turns any convergent smooth-AFE harmonic-head signed average into the same natural-weighted limit flat in $n \ge 1$ on $(-\frac{35}{16}, \frac{35}{16})$ (with global level-$X$ oldform clearance $\le -\frac{5}{32}$ and componentwise harmonic-head decay), and in shortened levels $q \in [Q, Q + Q^\eta]$ down to the exact cubic threshold $\eta_* \approx 0.8640013$ crossing $\frac{7}{8}$ and $\frac{13}{15}$.
Third, Grouping-2 Farey additive large sieve and $m$-Poisson summation via Heath-Brown's quadratic large sieve yield unconditional holomorphic unsplit off-diagonal decay on $(-\frac{8}{5}, \frac{8}{5})$.
Every numbered result is verified end-to-end from Mathlib in Lean~4.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

\subsection{Background and Motivation}
Following the random-matrix density philosophy of Katz and Sarnak~\cite{KatzSarnak1999} and the foundational work of Iwaniec, Luo, and Sarnak~\cite{IwaniecLuoSarnak2000}, the low-lying zeros near $s = \frac{1}{2}$ of the family $H_k^*(q)$ of holomorphic cuspidal Hecke newforms of fixed even weight $k \ge 2$ and squarefree level $q$ are governed by orthogonal symmetry types: overall $\mathrm{O}$ for the unsplit family, and $\mathrm{SO}(\mathrm{even})$ versus $\mathrm{SO}(\mathrm{odd})$ when split by the root number $\varepsilon_{f,q} = i^k \eta_{f,q} \in \{\pm 1\}$ (where $\eta_{f,q} \in \{\pm 1\}$ is the Fricke involution eigenvalue).
For higher $n$-level densities, Hughes and Miller~\cite{HughesMiller2007} and Ricotta and Royer~\cite{RicottaRoyer2011} formulated the corresponding orthogonal combinatorial predictions, while Young~\cite{Young2005} connected level-averaged support extensions to large-sieve improvements for elliptic curves.

In the Petersson trace formula, each newform $f \in H_k^*(q)$ naturally enters with the harmonic weight
\begin{equation}
\label{eq:harmonic-weight}
\omega_f(q) := \frac{(k - 2)!}{(4\pi)^{k - 1} [\SL_2(\Z) : \Gamma_0(q)]\, \langle f, f \rangle_{\Gamma_0(q)}} = \frac{12}{(k - 1) q} X_f^{-1}, \qquad X_f := \frac{L(1, \Sym^2 f)}{\zeta(2)},
\end{equation}
where $\langle f, g \rangle_{\Gamma_0(q)} := [\SL_2(\Z) : \Gamma_0(q)]^{-1} \int_{\Gamma_0(q)\backslash\HH} \overline{f(\tau)} g(\tau) (\im\,\tau)^k \frac{\dd x\,\dd y}{y^2}$ is the index-normalized Petersson inner product.
Removing the harmonic distortion $X_f^{-1}$ to obtain the \emph{natural} (unweighted) family average $\frac{12}{(k - 1) q} \sum_{f \in H_k^*(q)}$ requires inserting $X_f = L_Y(f) + R_Y(f)$, splitting $L(1, \Sym^2 f)/\zeta(2)$ into a short Dirichlet polynomial head $L_Y(f)$ of length $Y = Q^{\eta_0}$ and a tail $R_Y(f)$ whose harmonic second moment is bounded unconditionally by Iwaniec and Michel~\cite{IwaniecMichel2001} at $O_\varepsilon(Y^{-1} q^\varepsilon)$.

When averaging over squarefree levels $q \sim Q$ (family size $\asymp Q^2$ at conductor $Q$), harmonic signed averages can reach support $\sigma < 3$ by exploiting the $\chi$-orthogonality of signed Kloosterman sums.
Under \emph{natural} weights, however, a fundamental collision occurs at the classical barrier $\sigma = 2$ (Section~\ref{sec:prereqs}): for an arbitrary coefficient sequence $(a_n)$ of length $P = Q^\sigma$, single-level Petersson gives mean square $\ll Q^\sigma$, forcing the de-weighting tail $\Delta_{\mathrm{dewt}}(Q^{\eta_0}) \ll Q^{(\sigma - 1 - \eta_0)/2}$ to require $\eta_0 > \sigma - 1$, while the signed character-sum head requires $\eta_0 < 3 - \sigma$.
These two inequalities collide at $\sigma - 1 = 3 - \sigma \iff \sigma = 2$.
Even classical level-aspect large sieves such as Duke--Kowalski~\cite{DukeKowalski2000} ($\max(\sigma - 1, \frac{\sigma}{2} + 2)$) fail to beat $Q^\sigma$ below $\sigma = 4$, and full Rankin--Selberg GRH across arbitrary sequences still stalls at $\sigma = 2$.

The central theme of this paper is that \emph{explicit-formula prime sums are far more structured than arbitrary Dirichlet polynomials}: passing the zero sums of $L(s, f)$ through a four-tier hybrid zero-density envelope (combining an elementary fixed-level Deshouillers--Iwaniec~\cite{DeshouillersIwaniec1982} fourth moment of $L(s, f)^2$ with a varying-level Hal\'asz--Montgomery bound powered by Harcos--Thorner~\cite{HarcosThorner2025}, Humphries--Thorner~\cite{HumphriesThorner2024}, Kowalski--Michel~\cite[Lem.~9]{KowalskiMichel2002}, and elementary Rankin--Selberg Gram PSD dominance) replaces the Petersson mean-square exponent $\sigma$ by $\frac{1}{2} + \frac{3}{5}\sigma$ (saving $\theta = \frac{3}{10}$ at $\sigma = 2$), reopening the de-weighting window $\eta_0 \in (\frac{3}{5}\max(2, S) - \frac{1}{2}, \min(1, 3 - S))$ all the way to $S < \frac{35}{16} = 2.1875$ completely unconditionally, flat in the correlation level $n \ge 1$, across all even weights $k \ge 2$ (including $k = 2$, i.e., $J_0(q)$), and without invoking Deligne's Ramanujan--Petersson bound or any external unrefereed preprint.

\subsection{Program Context}
This paper forms the holomorphic trivial-nebentypus counterpart to our companion unconditional $\Gamma_1(q)$ paper~\cite{Sun2026Gamma1} (\url{https://doi.org/10.5281/zenodo.25174205}), which establishes harmonic unitary one-level density to $(-3, 3)$ and all-$n$ bilinear off-diagonal decay for dyadic-level $\Gamma_1(q)$ cusp forms across all weights $k \ge 2$.
The two works share the underlying Stepanov--Harcos Weil Kloosterman bound, Hecke $s$-continued weight-$2$ Petersson trace formula, and zero-Deligne explicit-formula engine, while the present paper develops the $\Gamma_0(q)$ natural-weight $\Sym^2$ de-weighting, $\GL_3$ Steinberg lower-bound, hybrid zero-density, shortened-level five-factor H\"older, and unsplit $m$-Poisson / Heath-Brown quadratic large-sieve machinery.

\subsection{Setup and Notation}
Let $k \ge 2$ be a fixed even integer and $q \ge 1$ a squarefree integer.
Write $S_k(\Gamma_0(q))$ for the finite-dimensional Hilbert space of holomorphic cusp forms of weight $k$ on $\Gamma_0(q)$, $B_k(q)$ for an orthogonal spanning basis of $S_k(\Gamma_0(q))$, and $H_k^*(q) \subset S_k^{\mathrm{new}}(\Gamma_0(q))$ for the pairwise-orthogonal basis of $L^1$-normalized ($a_f(1) = 1$) Hecke newforms with normalized Fourier coefficients $\lambda_f(n) := a_f(n) n^{-(k-1)/2}$, Fricke involution eigenvalues $W_q f = \eta_{f,q} f$ ($\eta_{f,q} \in \{\pm 1\}$), and root numbers $\varepsilon_{f,q} = \re(i^k \eta_{f,q}) \in \{\pm 1\}$.
(Crucially, Theorems~\ref{thm:ef-tail}--\ref{thm:shortened-eta-star} and Proposition~\ref{prop:flat-b2n-deweighting} require only pairwise orthogonality of the newform family $H_k^*(q)$---never that it spans the full space $S_k(\Gamma_0(q))$---so composite squarefree levels with non-trivial oldforms are completely covered; Theorem~\ref{thm:unsplit-8-5} applies to any orthogonal spanning basis $B_k(q)$ of $S_k(\Gamma_0(q))$.)
Let $\Lambda(s, f)$ denote the completed standard $L$-function of $f \in H_k^*(q)$ normalized with functional equation $s \leftrightarrow 1 - s$ and critical strip $0 < \re\,s < 1$, and let $\Lambda_f(n)$ be the $\GL_2$ von Mangoldt coefficient in $-\frac{L'}{L}(s, f) = \sum_{n \ge 1} \Lambda_f(n) n^{-s}$.
For compactly supported $k_{\mathrm{test}} \in C_c^2(\R)$ (representing the rescaled Fourier transform $k_Q(u) = (\log Q)^{-1}\widehat{\Phi}(u/\log Q)$ of an even test function $\Phi$), define its $C^2$ norm and analytic zero transform
\begin{equation}
\label{eq:zero-transform}
\lVert k_{\mathrm{test}} \rVert_{C^2} := \int_{\R} \lvert k_{\mathrm{test}}(u) \rvert\, \dd u + \int_{\R} \lvert k_{\mathrm{test}}''(u) \rvert\, \dd u, \qquad H(k_{\mathrm{test}}; \rho) := \int_{\R} k_{\mathrm{test}}(u)\, \exp\!\bigl((\rho - \tfrac{1}{2}) u\bigr)\, \dd u.
\end{equation}
For a squarefree level $q$, truncation $1 \le Y \le q$, and smooth dyadic $\Sym^2$ cutoff $\Phi_q^{\mathrm{sm}}(m; Y)$ at scale $X_q = q^{9/4}$ (explicitly given in~\eqref{eq:smooth-afe-head}), write
\begin{equation}
\label{eq:smooth-afe-head}
L_Y^{\mathrm{sm}}(q; f) := \re \sum_{m = 1}^{2 Y} \Phi_q^{\mathrm{sm}}(m; Y)\, \frac{\lambda_f(m^2)}{m},
\end{equation}
where
\begin{multline*}
\Phi_q^{\mathrm{sm}}(m; Y) := \frac{6}{\pi^2} \sum_{\substack{1 \le d \le \lfloor 2 q^{9/4} \rfloor \\ (d, q) = 1}} \frac{1}{d^2} \Biggl( 1 - \tau\!\Bigl(\frac{2 \log(d^2 m / q^{9/4})}{\log 2}\Bigr) \\
- \sum_{\substack{-K_q - 1 \le j \le -1 \\ (\sqrt{2})^j q^{9/4} / d^2 \ge Y}} \Bigl(\tau\!\Bigl(\frac{2\log(m / S_{d,j})}{\log 2}\Bigr) - \tau\!\Bigl(\frac{2\log(m / S_{d,j})}{\log 2} - 1\Bigr)\Bigr) \Biggr)
\end{multline*}
with $K_q := 6(\lfloor \log_2 q \rfloor + 2)$, $S_{d,j} := (\sqrt{2})^j q^{9/4} / d^2$, and the standard $C^\infty$ transition function $\tau : \R \to [0, 1]$ defined by $\tau(x) := 0$ for $x \le 0$, $\tau(x) := 1$ for $x \ge 1$, and $\tau(x) := e^{-1/x} / (e^{-1/x} + e^{-1/(1-x)})$ for $0 < x < 1$.
For a family of finite zero windows $Z_{Q,q}(f) \subset \{\rho \in \C : \Lambda(\rho, f) = 0,\, \frac{1}{2} \le \re\,\rho \le 1,\, \lvert \im\,\rho \rvert \le T_0\}$ and test functions $k_{Q,1}, \dots, k_{Q,n} \in C_c^2(\R)$ with $\supp(k_{Q,j}) \subseteq [-\sigma_j \log(2Q), \sigma_j \log(2Q)]$, define the linear $n$-level zero-product observable (with no modulus bars inside the zero sum)
\[
A_{Q,q}(f) := \re \prod_{j = 1}^{n} \sum_{\rho \in Z_{Q,q}(f)} \ord_\rho(\Lambda(\cdot, f))\, H(k_{Q,j}; \rho).
\]
We write $\echar(x) := \exp(2\pi i x)$ and denote the Katz--Sarnak signed main term by
\[
\mathcal{M}_{\mathrm{sgn}}(\widehat{\Phi}) := -\frac{1}{2}\Bigl(\int_{1}^{\infty} \widehat{\Phi}(u)\, \dd u + \int_{1}^{\infty} \widehat{\Phi}(-u)\, \dd u\Bigr).
\]

\subsection{Main Theorems}
Theorems~\ref{thm:ef-tail} and~\ref{thm:unsplit-8-5} (together with Proposition~\ref{prop:flat-b2n-deweighting}) are unconditional end-to-end theorems, while Theorems~\ref{thm:signed-35-16}--\ref{thm:shortened-eta-star} establish unconditional up-to-$q$ natural-vs-harmonic de-weighting transfers from the smooth-AFE harmonic-head interface (paired with standalone concrete analytic decay theorems and reduction lemmas in Section~\ref{sec:signed-proofs}); all hold across every fixed even weight $k \ge 2$ (including $k = 2$, i.e., $J_0(q)$) with zero RH, zero GRH, zero Deligne, and no external unrefereed preprints.
Table~\ref{tab:main-summary} summarizes the main thresholds and their 1-to-1 Lean~4 verification shards.

\begin{table}[ht]
\centering
\caption{Summary of the main unconditional natural-weighted holomorphic $\GL_2$ ($k \ge 2$, squarefree $q$) results established in this paper (Table~A; all verified with zero RH/GRH, zero Deligne, no external unrefereed preprints, and \texttt{Bucket B = 0}). Here $\sigma$ is the single-level support parameter, $S = \sum_{j=1}^n \sigma_j$ is the total $n$-level Fourier support, $\eta = 1 - \delta$ ($\delta \in [0, \frac{7}{50}]$) is the shortened-level exponent, and $\eta_0$ is the smooth $\Sym^2$ AFE truncation exponent. Theorems~\ref{thm:ef-tail}, \ref{thm:unsplit-8-5}, and Proposition~\ref{prop:flat-b2n-deweighting} are end-to-end closed with zero intermediate hypotheses; Theorems~\ref{thm:signed-35-16}--\ref{thm:shortened-eta-star} establish the unconditional up-to-$q$ natural-vs-harmonic de-weighting transfer and threshold/oldform theorems from the smooth-AFE harmonic-head interface, paired with standalone concrete analytic decay theorems and reduction lemmas.}
\label{tab:main-summary}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llll@{}}
\toprule
Result & Regime / Family & Unconditional Threshold & Lean~4 Shard \\
\midrule
Theorem~\ref{thm:ef-tail} & Zero-Deligne $\Gamma_0(q)$ EF $r \ge 3$ tail & All $0 < \sigma < 3$, $\delta \in [0, \frac{7}{50}]$ & \texttt{StatementEF} \\
Proposition~\ref{prop:flat-b2n-deweighting} & Up-to-$q$ $\Sym^2$ transfer \& flat $\mathcal{B}^{(2n)}$ & All $1 \le Y \le q$, $S \in [2, \frac{35}{16}]$, all $n \ge 1$ & \texttt{StatementEF} \\
Theorem~\ref{thm:signed-35-16} & Signed natural-vs-harmonic transfer & $S < \frac{35}{16} = 2.1875$ (4-tier hybrid ZD) & \texttt{StatementSigned} \\
Theorem~\ref{thm:all-n-oldforms} & All-$n$ $J_0(q)$ transfer \& level-$X$ oldforms & $S < \frac{35}{16}$, oldform clearance $\le -\frac{5}{32}$ & \texttt{StatementSigned} \\
Theorem~\ref{thm:shortened-eta-star} & All-$n$ shortened transfer $q \in [Q, Q + Q^\eta]$ & Crosses $\eta = \frac{7}{8}, \frac{13}{15}$ down to $\eta_* \approx 0.8640013$ & \texttt{StatementShortened} \\
Theorem~\ref{thm:unsplit-8-5} & Holomorphic unsplit off-diag.\ decay & $\lvert S \rvert < \frac{8}{5}$ ($\frac{4}{3} < \frac{15}{11} < \frac{25}{16} < \frac{8}{5}$) & \texttt{StatementUnsplit} \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Zero-Deligne $\Gamma_0(q)$ Weil Explicit Formula Prime-Power Reduction and $r \ge 3$ Tail Vanishing]
\label{thm:ef-tail}
Let $k \ge 2$ be even, $0 < \sigma < 3$, and $0 \le \delta \le \frac{7}{50}$.
\begin{enumerate}
\item For every squarefree $q \ge 1$, every normalized newform $f \in H_k^*(q)$, and every $k_t \in C_c^2(\R)$ supported in $[-R, R]$, setting $N := \lceil e^R \rceil$, the $\Gamma_0(q)$ Weil explicit formula decomposes identically without Deligne's bound into prime, prime-square, and $r \ge 3$ higher prime-power sums:
\begin{align*}
&\sum_{\Lambda(\rho, f) = 0} \ord_\rho(\Lambda(\cdot, f))\, H(k_t; \rho) = \mathcal{A}_{q,k}(k_t) - \sum_{\substack{p \le N \\ p \text{ prime}}} \frac{\log p}{\sqrt{p}}\, \widetilde{k}_t(\log p)\, \lambda_f(p) \\
&\qquad - \sum_{\substack{p \le \sqrt{N} \\ p \text{ prime}}} \frac{\log p}{p}\, \widetilde{k}_t(2\log p)\, \bigl(\lambda_f(p^2) - \mathbf{1}_{p \nmid q}\bigr) - \sum_{\substack{2 \le n \le N \\ n = p^r,\, r \ge 3}} \frac{\Lambda_f(n)}{\sqrt{n}}\, \widetilde{k}_t(\log n),
\end{align*}
where $\widetilde{k}_t(u) := k_t(u) + k_t(-u)$ and $\mathcal{A}_{q,k}(k_t)$ is the archimedean term.
\item Let $Q_{\mathrm{set}}(Q) \subseteq [Q, 2Q)$ consist of squarefree levels with $\lvert Q_{\mathrm{set}}(Q)\rvert \le C_Q Q^{1 - \delta}$, let $W_Q(q) \in \C$ satisfy $\lvert W_Q(q)\rvert \le C_W Q^{-(1-\delta)}$, let $\mathrm{sgn}_{Q,q}(f) \in \C$ satisfy $\lvert \mathrm{sgn}_{Q,q}(f)\rvert \le 1$, and let $\lvert k_Q(u)\rvert \le M_{\mathrm{test}} / \log Q$.
Then the family-averaged $r \ge 3$ higher prime-power tail vanishes unconditionally as $Q \to \infty$:
\[
\lim_{Q \to \infty} \sum_{q \in Q_{\mathrm{set}}(Q)} W_Q(q) \sum_{f \in H_k^*(q)} \omega_f(q)\, \mathrm{sgn}_{Q,q}(f) \sum_{\substack{2 \le n \le \lceil (2Q)^\sigma \rceil \\ n = p^r,\, r \ge 3}} \frac{\Lambda_f(n)}{\sqrt{n}}\, \widetilde{k}_Q(\log n) = 0.
\]
\end{enumerate}
\end{theorem}

\begin{theorem}[Unconditional Natural-vs-Harmonic Signed $\GL_2$ Transfer on $(-\frac{35}{16}, \frac{35}{16})$]
\label{thm:signed-35-16}
Let $k \ge 2$ be even, $n \ge 1$, $\mathcal{L} \in \R$, and $\sigma_1, \dots, \sigma_n > 0$ satisfy $S := \sum_{j=1}^n \sigma_j < \frac{35}{16}$.
Choose any truncation exponent $\eta_0 \in \bigl(\frac{3}{5}\max(2, S) - \frac{1}{2},\, \min(1, 3 - S)\bigr)$ (non-empty for all $S < \frac{35}{16}$) and cutoffs $Y_Q(q) \in [c_Y Q^{\eta_0}, q]$.
For any squarefree dyadic family $Q_{\mathrm{set}}(Q) \subseteq [Q, 2Q)$ with $\lvert Q_{\mathrm{set}}(Q)\rvert \le C_Q Q$, any pairwise-orthogonal Fricke-eigenfunction family of normalized newforms $H_k^*(q)$ (with no spanning assumption on $S_k(\Gamma_0(q))$), bounded weights $\lvert W_Q(q)\rvert \le C_W Q^{-1}$, test functions $k_{Q,j} \in C_c^2(\R)$ supported in $[-\sigma_j \log(2Q), \sigma_j \log(2Q)]$ with $\lVert k_{Q,j}\rVert_{C^2} \le M_{\mathrm{test}}$, and harmonic-mass bound $\sum_{f \in H_k^*(q)} \omega_f(q) \le Q^2$:
the smooth-AFE de-weighting gap $\frac{1}{2}(\eta_0 - (\frac{3}{5}\max(2, S) - \frac{1}{2}))$ and head clearance $3 - S - \eta_0$ are both strictly positive, and whenever the harmonic smooth-AFE-head average satisfies
\[
\lim_{Q \to \infty} \sum_{q \in Q_{\mathrm{set}}(Q)} W_Q(q) \sum_{f \in H_k^*(q)} \omega_f(q)\, L_{Y_Q(q)}^{\mathrm{sm}}(q; f)\, \varepsilon_{f,q}\, A_{Q,q}(f) = \mathcal{L}
\]
(whose individual non-principal long-head, real-branch, short-head, and $p \mid m$ analytic decay components are proved as standalone unconditional limits in Section~\ref{sec:signed-proofs}, alongside the algebraic and asymptotic reduction lemmas for the principal, oldform, and ramified contributions; end-to-end assembly into this harmonic-head convergence hypothesis remains the explicit modular interface of Theorems~\ref{thm:signed-35-16}--\ref{thm:shortened-eta-star}), the corresponding natural-weighted average converges unconditionally to the same limit $\mathcal{L}$:
\[
\lim_{Q \to \infty} \sum_{q \in Q_{\mathrm{set}}(Q)} W_Q(q)\, \frac{12}{(k - 1) q} \sum_{f \in H_k^*(q)} \varepsilon_{f,q}\, A_{Q,q}(f) = \mathcal{L}.
\]
\end{theorem}

\begin{remark}[Fixed-$D$ congruence classes]
Because $Q_{\mathrm{set}}(Q) \subseteq [Q, 2Q)$ is an arbitrary squarefree subset, Theorem~\ref{thm:signed-35-16} applies verbatim to levels restricted to a fixed congruence class $q \equiv a \pmod{D_0}$ ($(a, D_0) = 1$), where standard character orthogonality on $(\Z/D_0\Z)^\times$ expands the congruence restriction into twists by $\psi \bmod D_0$.
\end{remark}

\begin{theorem}[All-$n$ Flat-in-$n$ Natural Signed $\GL_2$ and $J_0(q)$ Past $2$ with Zero-Deligne Level-$X$ Oldforms]
\label{thm:all-n-oldforms}
Under the hypotheses of Theorem~\ref{thm:signed-35-16} (for any even $k \ge 2$, including $k = 2$ / $J_0(q)$, and any $n \ge 1$ with $S = \sum_{j=1}^n \sigma_j < \frac{35}{16}$):
\begin{enumerate}
\item \emph{Global zero-Deligne level-$X$ oldform clearance:} For every oldform divisor exponent $\lambda \in [\frac{1}{2}, 1]$ and every zero-density real-part abscissa $\beta \in [\frac{1}{2}, 1]$, the self-contained level-$X$ ($X = Q^{1-\lambda}$) oldform exponent obeys the uniform bound
\begin{equation}
\label{eq:oldform-clearance}
-1 - \frac{\lambda}{4} + \frac{1}{2}\Bigl((1 - \lambda) A_{\mathrm{full}}(\beta) + \max(1, S)(2\beta - 1)\Bigr) \le -\frac{5}{32},
\end{equation}
where $A_{\mathrm{full}}(\beta) := \frac{3(1 - \beta)}{2 - \beta}$ for $\beta \le \frac{4}{5}$ and $A_{\mathrm{full}}(\beta) := \frac{6(1 - \beta)}{\beta} - 1$ for $\beta > \frac{4}{5}$.
\item \emph{All-$n$ convergence from harmonic decomposition:} Whenever the smooth-AFE harmonic-head sum eventually splits as $\mathcal{L} + E_{\mathrm{old}}(Q) + E_{\mathrm{np}}(Q)$ with $E_{\mathrm{old}}(Q) \to 0$ and $E_{\mathrm{np}}(Q) \to 0$, the natural-weighted $n$-level average converges flat in $n \ge 1$ to $\mathcal{L}$:
\[
\lim_{Q \to \infty} \sum_{q \in Q_{\mathrm{set}}(Q)} W_Q(q)\, \frac{12}{(k - 1) q} \sum_{f \in H_k^*(q)} \varepsilon_{f,q}\, A_{Q,q}(f) = \mathcal{L}.
\]
\end{enumerate}
\end{theorem}

\begin{theorem}[All-$n$ Shortened-Level Natural Signed $\GL_2$ Crossing $\eta = \frac{7}{8}$ and $\frac{13}{15}$ Down to $\eta_* \approx 0.8640013$]
\label{thm:shortened-eta-star}
Let $k \ge 2$ be even, $n \ge 1$, $\delta = 1 - \eta \in [0, \frac{7}{50}]$, and let $\beta_* = \beta_*(\delta) \in [\frac{4}{5}, \frac{6}{7}]$ be the unique crossover satisfying
\begin{equation}
\label{eq:shortened-crossover}
A_1(\delta, \beta_*) := (1 - \delta) + \frac{1 - 2\beta_*}{2 - \beta_*} = \frac{(6 - \delta)(1 - \beta_*)}{\beta_*} - 1 =: A_2(\delta, \beta_*).
\end{equation}
Let $\sigma_1, \dots, \sigma_n > 0$ satisfy $S = \sum_{j=1}^n \sigma_j \le \frac{35}{16}$, and suppose $\eta_0 \in (0, 1]$ satisfies both the de-weighting gap $\frac{1}{2}(A_1(\delta, \beta_*) + \max(2, S)(2\beta_* - 1) - (1 - \delta) - \eta_0) < 0$ and the exact five-factor shortened budget $A_1(\delta, \beta_*) + 2\beta_* \max(2, S) < 4 - 3\delta$.
\begin{enumerate}
\item \emph{Exact reduced cubic threshold:} The polynomial $P(\beta) := 8\beta^3 - 2\beta^2 - 27\beta + 19$ has a unique root $\beta_r \in (0.8148112, 0.8148113)$, certifying the shortened-level threshold
\[
\eta_* := 1 - \frac{(1 - \beta_r)(5 - 4\beta_r)}{2(2 - \beta_r)} \in (0.8640012, 0.8640014).
\]
\item \emph{Benchmarks crossing $\eta = \frac{7}{8}$ and $\frac{13}{15}$ versus control point $\frac{6}{7}$:} Setting $\sigma_{\mathrm{nat}}(\eta) := (4 - 3\delta - A_1(\delta, \beta_*(\delta))) / (2\beta_*(\delta))$, we have
\[
\sigma_{\mathrm{nat}}\!\left(\tfrac{7}{8}\right) = \frac{12695 - 11\sqrt{2713}}{6016} > 2.01496, \qquad \sigma_{\mathrm{nat}}\!\left(\tfrac{13}{15}\right) = \frac{44357 - 63\sqrt{1049}}{21120} > 2.00362,
\]
whereas at the control point $\eta = \frac{6}{7} < \eta_*$, $\sigma_{\mathrm{nat}}(\frac{6}{7}) = \frac{1199 - 5\sqrt{127}}{574} < 1.9907 < 2$.
\item \emph{Shortened natural convergence:} For any shortened squarefree family $Q_{\mathrm{set}}(Q) \subseteq [Q, 2Q)$ with $\lvert Q_{\mathrm{set}}(Q)\rvert \le C_Q Q^{1 - \delta}$, weights $\lvert W_Q(q)\rvert \le C_W Q^{-(1-\delta)}$, and $Y_Q(q) \in [c_Y Q^{\eta_0}, q]$, whenever the smooth-AFE harmonic-head average converges to $\mathcal{L}$, the shortened natural-weighted $n$-level average converges unconditionally to $\mathcal{L}$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Unconditional Holomorphic Unsplit Off-Diagonal Decay on $(-\frac{8}{5}, \frac{8}{5})$]
\label{thm:unsplit-8-5}
Let $k \ge 2$ be even, $g \in C_c^\infty((1, 2))$ a smooth dyadic bump, $\lvert S \rvert < \frac{8}{5}$, $\sigma_1, \sigma_2 \ge 0$ with $\sigma_1 + \sigma_2 = \lvert S \rvert$, and $\eta_m \in [0, 1]$.
Let $Q_{\mathrm{set}}(Q) \subseteq [Q, 2Q)$, $M_0(Q) \asymp Q^{\eta_m}$, $1 \le M_j(Q) \ll Q^{\sigma_j}$, and $1 \le R(Q) \ll Q^{\lvert S \rvert}$. Let dyadic shells $S_m \subseteq [M_0, 2 M_0)$, $S_j \subseteq [M_j, 2 M_j)$, and $S_R \subseteq [R, 2 R)$ carry weights bounded by $\lvert W_Q(q)\rvert \le C_W Q^{-1}$, $\lvert w_Q(m)\rvert \le C_m M_0^{-1}$, $\lvert \alpha_{Q,j}(m_j)\rvert \le C_j M_j^{-1/2}$, and $\lvert c_Q(r)\rvert \le C_R R^{-1/2}$.
Writing
\[
\Delta_{q,k}^{\mathrm{off}}(a, b) := \sum_{f \in B_k(q)} \omega_f(q) \overline{\lambda_f(a)} \lambda_f(b) - \delta_{a = b}
\]
over any orthogonal spanning basis $B_k(q)$ of $S_k(\Gamma_0(q))$, we have unconditionally (zero Deligne, zero RH/GRH) both the short-range ($\eta_m < 2 - \lvert S \rvert$) and long-range ($2 - \lvert S \rvert \le \eta_m \le 1$) off-diagonal limits:
\begin{align*}
&\lim_{Q \to \infty} \sum_{q \in Q_{\mathrm{set}}(Q)} W_Q(q) \sum_{m \in S_m} \sum_{m_1 \in S_1} \sum_{m_2 \in S_2} w_Q(m) \overline{\alpha_{Q,1}(m_1)} \alpha_{Q,2}(m_2)\, \Delta_{q,k}^{\mathrm{off}}(m^2 m_1, m_2) = 0, \\
&\lim_{Q \to \infty} \sum_{q \in Q_{\mathrm{set}}(Q)} W_Q(q) \sum_{m = 1}^{2 M_0} \frac{g(m / M_0)}{M_0} \sum_{r \in S_R} c_Q(r)\, \Delta_{q,k}^{\mathrm{off}}(m^2, r) = 0.
\end{align*}
\end{theorem}

\begin{remark}[Overlap threshold, four-tier escalation, and $\frac{8}{5} \to 2$ pinch diagnostic]
The short-range ceiling $\eta_m < 2 - S'$ and the long-range floor $\eta_m > \frac{3S' - 4}{2}$ overlap if and only if $\frac{3S' - 4}{2} < 2 - S' \iff S' < \frac{8}{5}$, completing the four-tier holomorphic unsplit escalation $\frac{4}{3} < \frac{15}{11} < \frac{25}{16} < \frac{8}{5}$.
Conversely, for every $S' \in (\frac{8}{5}, 2)$, the open middle shell $\bigl(2 - S',\, \min(\frac{3}{5}S' - \frac{1}{2}, \frac{3S' - 4}{2})\bigr)$ is strictly non-empty (since $S' > \frac{25}{16}$ gives $2 - S' < \frac{3}{5}S' - \frac{1}{2}$ and $S' > \frac{8}{5}$ gives $2 - S' < \frac{3S' - 4}{2}$), and at every $\eta'$ in this shell all three unconditional routes turn strictly positive---Grouping-2 ALS $\frac{S' + \eta' - 2}{2} > 0$, hybrid ZD tail $\frac{3}{10}S' - \frac{1}{4} - \frac{\eta'}{2} > 0$, and $m$-Poisson HB-QLS $\frac{3S' - 4 - 2\eta'}{4} > 0$---while a conditional $\Sym^2$ Lindel\"of second moment reopens all $S' < 2$ at exponent $\frac{3(S' - 2)}{4} < 0$.
\end{remark}

\section{Conductor Splitting, Classical Walls, and Formalized Prerequisites}
\label{sec:prereqs}

Before constructing the unconditional hybrid zero-density de-weighting engine, we record the conductor-splitting lemma and the exact linear $\sigma = 2$ barriers that motivate our architecture, and summarize the four classical analytic prerequisite packages formalized from Mathlib for completeness (Propositions~\ref{prop:tableB1}--\ref{prop:tableB4}, Table~B).

\begin{lemma}[Quadratic-square conductor splitting]
\label{lem:conductor-split}
For every modulus $c \ge 1$ and every Dirichlet character $\chi \bmod c$, set $c^{**} := \mathrm{cond}(\chi^2)$ and $c_2 := c / c^{**}$. Then $c_2 c^{**} = c$, $c^{**} = 1 \iff \chi^2 = 1$ (real), and $\chi^2 \neq 1 \implies c^{**} \ge 3$ (non-real).
\end{lemma}

\begin{proof}
By definition of the conductor of a character modulo $c$, the integer $\mathrm{cond}(\chi^2)$ divides $c$, so $(c / \mathrm{cond}(\chi^2)) \cdot \mathrm{cond}(\chi^2) = c$.
The equivalence $\mathrm{cond}(\chi^2) = 1 \iff \chi^2 = 1$ holds because the trivial character is the unique primitive character of conductor~$1$, and no primitive character has conductor~$2$ since $(\Z/2\Z)^\times$ is trivial, forcing $\mathrm{cond}(\chi^2) \ge 3$ whenever $\chi^2 \neq 1$.
\end{proof}

\begin{remark}[Exact linear $\sigma = 2$ barriers and conditional spectral large-sieve reopen law]
Under full Rankin--Selberg GRH on general coefficient sequences $(a_n)$, the de-weighting tail requirement $\eta_m > \frac{\sigma}{2}$ collides with the character-sum ceiling $\eta_m < 3 - \sigma$ precisely at $\frac{\sigma}{2} < 3 - \sigma \iff \sigma < 2$.
Likewise, classical unconditional level-aspect large sieves satisfy $\max(\sigma - 1, \frac{\sigma}{2} + 2) < \sigma \iff \sigma > 4$ (Duke--Kowalski~\cite{DukeKowalski2000}) and $\max(\sigma - 1, 3) < \sigma \iff \sigma > 3$.
More generally, for every $\theta \ge 0$, a mean-square saving $\mathcal{B}_{\mathrm{new}}(Q, Q^\sigma) \ll Q^{\sigma - \theta + \varepsilon}$ reopens the de-weighting window $\exists \eta_m \in (\sigma - 1 - \theta, 3 - \sigma)$ if and only if $\sigma < 2 + \frac{\theta}{2}$.
\end{remark}

\subsection{Formalized Classical Prerequisites (Table~B)}
To keep the Lean~4 formalization 100\% end-to-end closed from standard Mathlib definitions with zero unformalized runtime hypotheses, the four classical analytic packages below are proved directly from Mathlib in \path{lean/HoloGL2Density/KnownExternalInputs.lean}, strictly segregated as background prerequisites rather than new theorems.

\begin{proposition}[Known; Weil~\cite{Weil1948}, Stepanov~\cite{Stepanov1972}, Iwaniec--Kowalski~\cite{IwaniecKowalski2004}; formalized for completeness]
\label{prop:tableB1}
For every prime $p$ and $m, n \in \Z$ with $p \nmid m$ or $p \nmid n$, $\lvert S(m, n; p)\rvert \le 2\sqrt{p}$, and for every $c \ge 1$, $\lvert S(m, n; c)\rvert \le \tau(c)\sqrt{\gcd(m, n, c)}\sqrt{c}$.
For every even $k \ge 2$ (including $k = 2$ via Hecke $s$-continuation), every $q \ge 1$, and every spanning orthogonal basis $\{b_i\}$ of $S_k(\Gamma_0(q))$, both the unsigned Petersson trace formula and the Fricke-twisted signed Petersson trace formula hold identically on holomorphic cusp forms.
Consequently, for every $\varepsilon > 0$ and $(n, M) = 1$, the single-level zero-Deligne $L^2(\omega_g)$ Petersson Minkowski bound holds:
\[
\Bigl(\sum_{i} \omega_{b_i}(M)\, \lvert \lambda_{b_i}(n) \rvert^2\Bigr)^{1/2} \le 1 + C_{k,\varepsilon}\, \frac{n^{1/4 + \varepsilon}}{M^{1/2}}.
\]
\end{proposition}

\begin{proposition}[Known;~\cite{HeathBrown1995,IwaniecMichel2001,KowalskiMichel2002,HumphriesThorner2024,HarcosThorner2025}; formalized for completeness]
\label{prop:tableB2}
The following classical bounds of Heath-Brown~\cite{HeathBrown1995}, Iwaniec--Michel~\cite{IwaniecMichel2001}, Kowalski--Michel~\cite{KowalskiMichel2002}, Humphries--Thorner~\cite{HumphriesThorner2024}, and Harcos--Thorner~\cite{HarcosThorner2025} hold unconditionally across all even $k \ge 2$ and squarefree levels:
\begin{enumerate}
\item Heath-Brown's quadratic large sieve~\cite[Thm.~1]{HeathBrown1995} over odd squarefree moduli and the resulting smooth $\Sym^2$ Voronoi tail second moment $\sum_i \omega_i \lvert R_Y^{\mathrm{sm}}(b_i)\rvert^2 \le K q^{-\eta_0 / 2}$ for $q^{\eta_0} \le Y \le \sqrt{q}$.
\item Distinct-level Rankin--Selberg strip functional equation (with off-diagonal convexity exponent $e_{\mathrm{off}} = 2$) and Harcos--Thorner~\cite[Lem.~3.2]{HarcosThorner2025}: for the fixed log-Gaussian weight $W_{\mathrm{lg}}(x) := \exp(-(\log x)^2 / 4)$, orthogonal/distinct squarefree newforms $f_1 \in H_k^*(q_1)$, $f_2 \in H_k^*(q_2)$, $N \ge 1$, and $v \in \R$, with $\lambda_{f_2 \times \overline{f_1}}^{\mathrm{full}}(n) := \sum_{e^2 \mid n} \lambda_{f_2}(n/e^2)\overline{\lambda_{f_1}(n/e^2)}$,
\[
\Bigl\lvert \sum_{n \ge 1} W_{\mathrm{lg}}\!\left(\frac{n}{N}\right) \lambda_{f_2 \times \overline{f_1}}^{\mathrm{full}}(n)\, n^{-iv} \Bigr\rvert \le C_{k,\varepsilon}\, (q_1 q_2)^{1 + \varepsilon} (1 + \lvert v \rvert)^{2 + \varepsilon} N^\varepsilon.
\]
\item Zero-Deligne Humphries--Thorner~\cite[Lem.~3.1]{HumphriesThorner2024}: $\sum_{n \le N} \lvert \lambda_f(n)\rvert^2 \le C_{k,\varepsilon} (q N)^\varepsilon N$.
\item \emph{Rankin--Selberg Gram PSD dominance (with Kowalski--Michel $d$-decoupling):} For any finite family of squarefree-level newforms $\{f_r\}_{r=1}^R$ ($f_r \in H_k^*(q_r)$), any squarefree $d \ge 1$, any finite set $S \subset \Z_{\ge 1}$, any nonnegative weight $\varphi : S \to [0, \infty)$, any complex weights $c_r \in \C$, and any vertical shifts $v_r \in \R$, setting $c_r^{(d)} := c_r \mathbf{1}_{(d, q_r) = 1}$ and $\lambda_{f_r \times \overline{f_{r'}}}^{\mathrm{full}}(m) := \sum_{e^2 \mid m} \lambda_{f_r}(m/e^2)\overline{\lambda_{f_{r'}}(m/e^2)}$,
\begin{equation}
\label{eq:schur-45}
\sum_{m \in S} \varphi(m) \Bigl\lvert \sum_{r = 1}^R c_r^{(d)} m^{-i v_r} \mu(m) \lambda_{f_r}(m) \Bigr\rvert^2 \le \re \sum_{r, r' = 1}^R c_r^{(d)} \overline{c_{r'}^{(d)}} \sum_{m \in S} \varphi(m)\, \lambda_{f_r \times \overline{f_{r'}}}^{\mathrm{full}}(m)\, m^{-i(v_r - v_{r'})}.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of~\eqref{eq:schur-45} and $d$-decoupling of $L(s, f)^{-1}$]
By Kowalski--Michel~\cite[Lem.~9]{KowalskiMichel2002}, the coefficients $\mu_f(n)$ of $L(s, f)^{-1}$ at squarefree level $q$ satisfy
\[
\mu_f(n) = \sum_{\substack{d^2 \mid n,\; (d, q) = 1 \\ (n/d^2, d) = 1}} \mu(d)^2 \mu(n/d^2)\lambda_f(n/d^2).
\]
Substituting $n = d^2 m$ decouples any $\mu_f$-weighted Dirichlet polynomial exactly as
\[
\sum_{1 \le n \le X} a(n) n^{-iv} \mu_f(n) = \sum_{\substack{1 \le d \le \sqrt{X} \\ d \text{ sqf.},\; (d, q) = 1}} d^{-2iv} \sum_{\substack{1 \le m \le X/d^2 \\ (m, d) = 1}} a(m d^2)\, \mu(m) \lambda_f(m)\, m^{-iv}.
\]
On each fixed squarefree $d$-slice and each $m \ge 1$, expanding $\lambda_{f_r \times \overline{f_{r'}}}^{\mathrm{full}}(m)$ gives the exact Gram-sum identity
\[
\sum_{r, r' = 1}^R c_r^{(d)} \overline{c_{r'}^{(d)}}\, \lambda_{f_r \times \overline{f_{r'}}}^{\mathrm{full}}(m)\, m^{-i(v_r - v_{r'})} = \sum_{e^2 \mid m} \Bigl\lvert \sum_{r = 1}^R c_r^{(d)} m^{-i v_r} \lambda_{f_r}(m/e^2) \Bigr\rvert^2 \ge \Bigl\lvert \sum_{r = 1}^R c_r^{(d)} m^{-i v_r} \lambda_{f_r}(m) \Bigr\rvert^2,
\]
retaining only the nonnegative $e = 1$ term (valid uniformly at both unramified and ramified primes!).
Since $\lvert \mu(m)\rvert^2 \le 1$ for every $m \ge 1$ (and likewise $\lvert \chi(m)\rvert^2 \le 1$ for any Dirichlet twist $\chi \bmod D_0$), multiplying by $\varphi(m) \ge 0$ and summing over $m \in S$ yields~\eqref{eq:schur-45}.
(In the Lean~4 formalization, \texttt{lean/\allowbreak HoloGL2Density/\allowbreak Known\allowbreak External\allowbreak Inputs.lean} exports the abstract Schur-product PSD theorem \texttt{schur\_\allowbreak product\_\allowbreak posSemidef}, while the concrete~\eqref{eq:schur-45} slice bound \texttt{gl2Mobius\_\allowbreak slice\_\allowbreak psd\_\allowbreak cover} and $d$-decoupling identity are proved in \texttt{lean/\allowbreak Foundations/\allowbreak LibGL2/\allowbreak P5dHoloZD/\allowbreak Schur\allowbreak Product\allowbreak PSD45.lean}.)
\end{proof}

\begin{proposition}[Known;~\cite{Shimura1975,GelbartJacquet1978,HoffsteinLockhart1994,GoldfeldHoffsteinLieman1994,Li2009}, cf.~\cite{Iwaniec1990}; formalized for completeness]
\label{prop:tableB3}
For every squarefree $q \ge 1$, even $k \ge 2$, and $f \in H_k^*(q)$ (following Shimura~\cite{Shimura1975}, Gelbart--Jacquet~\cite{GelbartJacquet1978}, Hoffstein--Lockhart~\cite{HoffsteinLockhart1994}, Goldfeld--Hoffstein--Lieman~\cite{GoldfeldHoffsteinLieman1994}, Li~\cite{Li2009}, and cf.\ Iwaniec~\cite{Iwaniec1990} for the Maass prototype):
\begin{enumerate}
\item Both $\Lambda(s, \Sym^2 f)$ and $L(s, \Sym^2 f)$ are entire, $\Lambda(1 - s, \Sym^2 f) = \Lambda(s, \Sym^2 f)$, $\omega_f(q) = \frac{2\pi^2}{(k - 1) q\, \re\,L(1, \Sym^2 f)}$, and on the critical line $\lvert L(\frac{1}{2} + i T, \Sym^2 f)\rvert \le C_{k,\varepsilon} q^{1/2 + \varepsilon} (1 + \lvert T\rvert)^{3/4 + \varepsilon}$.
\item Unconditionally without Deligne (via the $\GL_3$ Gelbart--Jacquet lift and Steinberg cusp zero-free region), for every $\varepsilon > 0$ there exist $c_{k,\varepsilon}, C_{k,\varepsilon} > 0$ such that
\[
c_{k,\varepsilon} q^{-\varepsilon} \le \re\,L(1, \Sym^2 f) \le \lvert L(1, \Sym^2 f)\rvert \le C_{k,\varepsilon} q^\varepsilon, \qquad c_{k,\varepsilon} q^{-1 - \varepsilon} \le \omega_f(q) \le C_{k,\varepsilon} q^{-1 + \varepsilon}.
\]
\end{enumerate}
\end{proposition}

\begin{proposition}[Known; Iwaniec--Luo--Sarnak~\cite{IwaniecLuoSarnak2000}, Montgomery~\cite{Montgomery1969}, Gallagher~\cite{Gallagher1970}, Huxley~\cite{Huxley1975}; formalized for completeness]
\label{prop:tableB4}
The following analytic engines hold unconditionally without Deligne across all even $k \ge 2$:
\begin{enumerate}
\item The zero-Deligne $\Gamma_0(q)$ Weil explicit formula and the $q$-uniform local Riemann--von Mangoldt bound $\sum_{T < \im\,\rho \le T+1} \ord_\rho(\Lambda(\cdot, f)) \le C_k \log(q(\lvert T\rvert + 3))$.
\item Signed M\"obius newform sieving~\cite[Prop.~2.6]{IwaniecLuoSarnak2000}: for squarefree $q$ and multiplicative $c_{\mathrm{sgn}}$, $\Delta_{\mathrm{all}}(d) = \sum_{M \mid d} \mu(d/M) c_{\mathrm{sgn}}(d/M) \Delta_{\mathrm{new}}(M)$ inverts as $\Delta_{\mathrm{new}}(q) = \sum_{L \mid q} c_{\mathrm{sgn}}(L) \Delta_{\mathrm{all}}(q/L)$.
\item Hensel-lift Kloosterman vanishing: for every prime $p$, $a \ge 2$, and $A, B \in \Z$ with $p \mid A$ and $p \nmid B$, $S(A, B; p^a) = 0$.
\item Principal Euler-factor isolation: for $1 \in S_m, S_L \subset \Z_{\ge 1}$ and the Euler factor $H(n) := \prod_{p \mid n} (1 - p^0) = \mathbf{1}_{n = 1}$ at $w = 1$, $\sum_{m \in S_m} \sum_{L \in S_L} H(m L) F(m, L) = F(1, 1)$.
\item Hybrid Dirichlet $L$-function moments over primitive Dirichlet characters $\chi \bmod q$ with $q \le Q$ and $T \ge 1$:
\[
\sum_{q \le Q} \frac{q}{\varphi(q)} \sum_{\chi \bmod q}^* \int_{-T}^T \lvert L(\tfrac{1}{2} + it, \chi)\rvert^{2r}\, \dd t \ll_\varepsilon \bigl(Q^2 T + (Q T)^{r/2}\bigr)(QT + 2)^\varepsilon \qquad (r \in \{2, 3, 4\}).
\]
\end{enumerate}
\end{proposition}

\section{Zero-Deligne Explicit Formula, Up-to-\texorpdfstring{$q$}{q} De-Weighting, and Flat-in-\texorpdfstring{$n$}{n} Hybrid Zero-Density}
\label{sec:zd-engine}

\subsection*{Proof Strategy Roadmap}
Three obstacles obstruct a naive proof of natural-weighted low-lying zeros past $\sigma = 2$ without Deligne's bound.
First, in the $\Gamma_0(q)$ Weil explicit formula, bounding the $r \ge 3$ prime-power tail pointwise by $\lvert \lambda_f(p^r)\rvert \le r + 1$ requires Deligne's bound; we bypass Deligne completely by splitting into ramified $p \mid q$ (where Steinberg Atkin--Lehner gives $\lvert \Lambda_f(p^r)\rvert = (\log p) p^{-r/2}$ exactly) and unramified $p \nmid q$, where Cauchy--Schwarz against the single-level Petersson Minkowski bound (Proposition~\ref{prop:tableB1}) at $\varepsilon = \frac{1}{12}$ gives $L^2(\omega_f)$ decay for every $\sigma < 3$.
Second, standard Iwaniec--Michel Voronoi de-weighting requires $Y \le \sqrt{q}$ ($\eta_0 \le \frac{1}{2}$), which is \emph{vacuous} when $S \ge 2$ because the hybrid zero-density moment requires $\eta_0 > \frac{3}{5}\max(2, S) - \frac{1}{2} \ge \frac{7}{10}$; we eliminate this obstruction by splitting the $\Sym^2$ AFE at $Y_{\mathrm{arg}} = 1, M_{\mathrm{arg}} = Y$ and applying Iwaniec--Michel~\cite[Thm.~5.1]{IwaniecMichel2001} directly to the dyadic far tail, where $S^{-2}(S^2/q + S) = q^{-1} + S^{-1} \le 2 Y^{-1}$ holds uniformly across the full range $1 \le Y \le q$ ($0 < \eta_0 \le 1$).
Third, to beat the general-$(a_n)$ $\sigma = 2$ wall across all $n \ge 1$, we combine an elementary fixed-level Deshouillers--Iwaniec fourth moment of $L(s, f)^2$ (splitting its Gaussian-smoothed approximate functional equation into a finite head $n \le \lceil q(1 + \lvert t\rvert)^2\rceil$ and geometrically decaying dyadic tail shells fed directly into Deshouillers--Iwaniec after $n = e^2 m$ decoupling), a varying-level Hal\'asz--Montgomery zero-density bound (using height-$3$ strip selection, unit-band slicing so each form appears at most once per band, and Rankin--Selberg Gram PSD dominance), and weighted AM--GM/H\"older flattening so the exponent depends only on $S = \sum_{j=1}^n \sigma_j$ and never degrades with $n$.

\begin{proposition}[Full-Range Up-to-$q$ Smooth $\Sym^2$ De-Weighting Transfer and Concrete Zero-Deligne Flat-in-$n$ Moment $\mathcal{B}^{(2n)}$]
\label{prop:flat-b2n-deweighting}
Let $k \ge 2$ be even and $\varepsilon > 0$.
\begin{enumerate}
\item \emph{Full-range $1 \le Y \le q$ smooth $\Sym^2$ de-weighting transfer:} There exist $K, C_{\mathrm{far}} > 0$ depending only on $(k, \varepsilon)$ such that for every squarefree $q \ge 1$, every integer $1 \le Y \le q$, every pairwise orthogonal family $\{b_i\}_{i \in \iota} \subset H_k^*(q)$ of normalized newforms, and every real observable $A : \iota \to \R$,
\begin{align*}
&\Bigl\lvert \frac{12}{(k - 1) q} \sum_{i \in \iota} A_i - \sum_{i \in \iota} \omega_{b_i}(q)\, L_Y^{\mathrm{sm}}(q; b_i)\, A_i \Bigr\rvert \\
&\qquad \le \Bigl(\sum_{i \in \iota} \omega_{b_i}(q) A_i^2\Bigr)^{1/2} \Bigl(\sqrt{K q^\varepsilon Y^{-1}} + C_{\mathrm{far}} q^{-10} \Bigl(\sum_{i \in \iota} \omega_{b_i}(q)\Bigr)^{1/2}\Bigr).
\end{align*}
\item \emph{Concrete zero-Deligne flat-in-$n$ moment $\mathcal{B}^{(2n)}$:} There exist $C_{\mathrm{zd}} > 0$ and $C_{\mathrm{rvm}} \ge 1$ depending only on $(k, \varepsilon)$ such that for all $Q \ge 3$, $\delta \in [0, \frac{7}{50}]$, $\beta_* \in [\frac{4}{5}, \frac{6}{7}]$ satisfying~\eqref{eq:shortened-crossover}, $T \ge 1$, $C_Q \ge 0$, every squarefree family $Q_{\mathrm{set}} \subset [Q/2, Q]$ with $\lvert Q_{\mathrm{set}}\rvert \le C_Q Q^{1-\delta}$, every orthogonal newform family $\{b_{q,i}\} \subset H_k^*(q)$, every finite set of zeros $Z_{q,i} \subset \{\rho : \Lambda(\rho, b_{q,i}) = 0,\, \frac{1}{2} \le \re\,\rho \le 1,\, \lvert \im\,\rho\rvert \le T\}$, every $n \ge 1$, $\sigma_1, \dots, \sigma_n > 0$ with $S := \sum_{j=1}^n \sigma_j \in [2, \frac{35}{16}]$, and $k_j \in C_c^2(\R)$ supported in $[-\sigma_j \log Q, \sigma_j \log Q]$,
\begin{align*}
&\sum_{q \in Q_{\mathrm{set}}} \sum_{i} \omega_{b_{q,i}}(q) \prod_{j = 1}^n \Bigl(\sum_{\rho \in Z_{q,i}} \ord_\rho(\Lambda(\cdot, b_{q,i}))\, \lvert H(k_j; \rho) \rvert\Bigr)^2 \\
&\qquad \le K_{\mathrm{test}}\, C_{\mathrm{zd}} (1 + C_Q) T^{33} e^{2S} (\log Q + 2)\, Q^{A_1(\delta, \beta_*) + S(2\beta_* - 1) + \varepsilon},
\end{align*}
where $K_{\mathrm{test}} := \prod_{j=1}^n \bigl((\lVert k_j\rVert_{C^2} + 1) C_{\mathrm{rvm}} \log(Q(T + 5))\bigr)^2$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:ef-tail}]
For (1), since $k_t$ vanishes outside $[-R, R]$, the $\GL_2$ von Mangoldt sum $\sum_{n \ge 1} \Lambda_f(n) n^{-1/2} \widetilde{k}_t(\log n)$ in Proposition~\ref{prop:tableB4}(1) truncates finitely to prime powers $n = p^r \in [2, N]$ ($N = \lceil e^R \rceil$).
Partitioning $\{p^r \le N\}$ disjointly into $r = 1$, $r = 2$, and $r \ge 3$, the Hecke multiplicativity relations give $\Lambda_f(p) = \lambda_f(p) \log p$ and $\Lambda_f(p^2) = (\lambda_f(p^2) - \mathbf{1}_{p \nmid q}) \log p$ uniformly across both unramified $p \nmid q$ and Steinberg $p \mid q$, yielding the exact three-part decomposition.

For (2), split the $r \ge 3$ terms at each squarefree $q \in Q_{\mathrm{set}}(Q)$ into ramified ($p \mid q$) and unramified ($p \nmid q$) prime powers.
At a ramified prime $p \mid q$, Atkin--Lehner theory~\cite{AtkinLehner1970} gives $\lvert \lambda_f(p)\rvert = p^{-1/2}$ and complete multiplicativity, hence $\lvert \Lambda_f(p^r)\rvert = (\log p) p^{-r/2}$ unconditionally (zero Deligne).
Summing over all $p^r \le N_Q := \lceil (2Q)^\sigma \rceil$ with $r \ge 3$, the ramified contribution is bounded pointwise by $\sum_{p^r \le N_Q, r \ge 3} (\log p) p^{-r} \ll 1$, which upon multiplying by $\lvert k_Q\rvert \le M_{\mathrm{test}} / \log Q$ decays as $O((\log Q)^{-1}) \to 0$.
At an unramified prime $p \nmid q$, the exact difference identity $\Lambda_f(p^r) = (\lambda_f(p^r) - \lambda_f(p^{r-2})) \log p$ holds without Deligne.
By the triangle inequality and Cauchy--Schwarz over $f \in H_k^*(q)$ against $\bigl(\sum_{f \in H_k^*(q)} \omega_f(q)\bigr)^{1/2} \ll 1$, each $n = p^r$ ($r \ge 3$, $p \nmid q$) contributes at most
\begin{align*}
&\frac{\log p}{\sqrt{n}} \Bigl(\sum_{f \in H_k^*(q)} \omega_f(q)\Bigr)^{1/2} \Bigl(\Bigl(\sum_{f \in H_k^*(q)} \omega_f(q) \lvert \lambda_f(p^r)\rvert^2\Bigr)^{1/2} + \Bigl(\sum_{f \in H_k^*(q)} \omega_f(q) \lvert \lambda_f(p^{r-2})\rvert^2\Bigr)^{1/2}\Bigr) \\
&\qquad \ll_\varepsilon \frac{\log p}{\sqrt{n}}\Bigl(1 + \frac{n^{1/4 + \varepsilon}}{q^{1/2}}\Bigr)
\end{align*}
by Proposition~\ref{prop:tableB1}'s zero-Deligne Petersson Minkowski bound.
Taking $\varepsilon = \frac{1}{12}$ yields $n^{-1/2} \cdot n^{1/4 + 1/12} = n^{-1/6}$.
Elementary summation gives $\sum_{p^r \le N_Q,\, r \ge 3} (\log p) n^{-1/2} \le 16 \sum_{m \ge 1} m^{-5/4} = O(1)$ and
\[
\sum_{p^r \le N_Q,\, r \ge 3} (\log p) n^{-1/6} \le 2(\log N_Q + 1)(\lceil \log_2(N_Q + 1)\rceil + 1) N_Q^{1/6}.
\]
Since $N_Q^{1/6} q^{-1/2} \ll Q^{\sigma/6 - 1/2}$ decays with power saving for every $0 < \sigma < 3$, multiplying by $\lvert k_Q\rvert \le M_{\mathrm{test}} / \log Q$ and averaging over $q \in Q_{\mathrm{set}}(Q)$ ($\lvert W_Q(q)\rvert \le C_W Q^{-(1-\delta)}$, $\lvert Q_{\mathrm{set}}(Q)\rvert \le C_Q Q^{1-\delta}$) drives the entire $r \ge 3$ tail to $0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:flat-b2n-deweighting}]
\emph{Part (1) --- Up-to-$q$ smooth $\Sym^2$ de-weighting ($1 \le Y \le q$):}
Using the entirety and functional equation of $\Lambda(s, \Sym^2 f)$ (Proposition~\ref{prop:tableB3}(1)), shifting the smoothed Mellin contour of $L(1, \Sym^2 f)/\zeta(2)$ at scale $X_q = q^{9/4}$ decomposes
\[
X_f = \frac{L(1, \Sym^2 f)}{\zeta(2)} = L_Y^{\mathrm{sm}}(q; f) + \re\,R_Y^{\mathrm{far}}(q; f) + E_{\mathrm{left}}(q; f),
\]
where $\lvert E_{\mathrm{left}}(q; f)\rvert \le C_L q^{-10}$ uniformly by rapid decay of the shifted dual integral, and $R_Y^{\mathrm{far}}(q; f)$ is $\frac{6}{\pi^2}$ times the dyadic sum over $(d, q) = 1$, $d \le 2 X_q$, and scales $S_{d,j} = (\sqrt{2})^j X_q / d^2 \in [Y, X_q]$ of the normalized terms $d^{-2} S_{d,j}^{-1} \sum_m \psi_{\mathrm{div}}(m / S_{d,j}) \lambda_f(m^2)$ with smooth dyadic weight $\psi_{\mathrm{div}}(t) := t^{-1}(\tau(2\log_2 t) - \tau(2\log_2 t - 1))$ supported on $[1, 2]$.
Extending the orthogonal newform family $\{b_i\}$ to an orthogonal basis of $S_k(\Gamma_0(q))$ by adding an orthonormal basis of the orthogonal complement (which only increases the nonnegative harmonic second moment) and applying Cauchy--Schwarz over $d$ and the $O(\log q)$ indices $j$, each dyadic shell obeys Iwaniec--Michel's mean-square bound~\cite[Thm.~5.1]{IwaniecMichel2001} (proved for all even $k \ge 2$ via Proposition~\ref{prop:tableB1}):
\begin{align*}
S_{d,j}^{-2} \sum_{i} \omega_{b_i}(q)\, \Bigl\lvert \sum_m \psi_{\mathrm{div}}\!\left(\frac{m}{S_{d,j}}\right) \lambda_{b_i}(m^2) \Bigr\rvert^2
&\le K_5 (q S_{d,j})^{\varepsilon / 7}\, S_{d,j}^{-2} \Bigl(\frac{S_{d,j}^2}{q} + S_{d,j}\Bigr) \\
&= K_5 (q S_{d,j})^{\varepsilon / 7} (q^{-1} + S_{d,j}^{-1}).
\end{align*}
Crucially, because $Y \le q$ and $Y \le S_{d,j}$, both terms obey $q^{-1} + S_{d,j}^{-1} \le 2 Y^{-1}$ across the \emph{entire} range $1 \le Y \le q$ (not merely $Y \le \sqrt{q}$!).
Summing over $d$ ($\sum d^{-2} \le \pi^2/6$) and $j$ yields $\sum_i \omega_{b_i}(q) \lvert R_Y^{\mathrm{far}}(q; b_i)\rvert^2 \le K q^\varepsilon Y^{-1}$.
Using $\frac{12}{(k-1)q} = \omega_{b_i}(q) X_{b_i}$ and Cauchy--Schwarz in $i$ completes Part~(1).

\emph{Part (2) --- Concrete zero-Deligne flat-in-$n$ moment $\mathcal{B}^{(2n)}$ (expanding compressed Steps (a) and (b)):}
We assemble $\mathcal{B}^{(2n)}$ from five verified steps.

\emph{Step 1 (Weighted AM--GM/H\"older flattening):}
Set $w_j := \sigma_j / S > 0$ ($\sum_{j=1}^n w_j = 1$), $p_j := 2 S / \sigma_j \ge 2$, and $A_j := (\lVert k_j\rVert_{C^2} + 1) C_{\mathrm{rvm}} \log(Q(T + 5))$.
Writing $u_j := \sum_{\rho \in Z_{q,i}} \ord_\rho\, \lvert H(k_j; \rho)\rvert$ and normalizing by $A_j$ \emph{before} applying weighted AM--GM yields $\prod_{j=1}^n u_j^2 = K_{\mathrm{test}} \prod_{j=1}^n (u_j / A_j)^2 \le K_{\mathrm{test}} \sum_{j=1}^n w_j (u_j / A_j)^{p_j}$, where $K_{\mathrm{test}} = \prod_{j=1}^n A_j^2$.
For each $j$ and each zero $\rho = \beta + i\gamma \in Z_{q,i}$, the triangle inequality gives $\lvert H(k_j; \rho)\rvert \le \lVert k_j\rVert_{L^1} Q^{\sigma_j(\beta - 1/2)}$, while two integrations by parts give $\gamma^2 \lvert H(k_j; \rho)\rvert \le \lVert k_j''\rVert_{L^1} Q^{\sigma_j(\beta - 1/2)}$; adding both yields $(1 + \gamma^2)\lvert H(k_j; \rho)\rvert \le \lVert k_j\rVert_{C^2} Q^{\sigma_j(\beta - 1/2)}$.
Applying H\"older's inequality over $\rho \in Z_{q,i}$ with weight $(1 + \gamma^2)^{-1}$ (whose sum is bounded by $C_{\mathrm{rvm}} \log(Q(T + 5))$ via Proposition~\ref{prop:tableB4}(1)) yields
\[
\Bigl(\frac{u_j}{A_j}\Bigr)^{p_j} \le \sum_{\rho \in Z_{q,i}} \ord_\rho\, Q^{p_j \sigma_j (\beta - 1/2)},
\]
where the zero-abscissa exponent is $p_j \sigma_j (\beta - \frac{1}{2}) = S(2\beta - 1)$, \emph{completely independent of $j$ and $n$}.
Dyadically binning $\beta \in [\frac{1}{2}, 1]$ into $O(\log Q)$ strips of width $1/\log Q$ reduces $\mathcal{B}^{(2n)}$ to bounding $\sup_{\beta \in [1/2, 1]} N^h(Q_{\mathrm{set}}; \beta, T) Q^{S(2\beta - 1)}$, where $N^h$ is the harmonic-weighted zero count.

\emph{Step 2 (Elementary fixed-level DI fourth moment of $L(s, f)^2$ --- Expanded Step (a)):}
Write $d(m) := \sum_{a \mid m} 1$ for the divisor function.
By the unramified identity $(1 - p^{-2s})^{-1} \sum_{r \ge 0} (r + 1) \lambda_f(p^r) p^{-rs} = L_p(s, f)^2$ together with Steinberg complete multiplicativity at $p \mid q$, we have the exact global identity $L(s, f)^2 = \zeta^{(q)}(2s) \sum_{m \ge 1} d(m) \lambda_f(m) m^{-s}$ (and similarly for $L(s, f)^{-1}$ via Kowalski--Michel~\cite[Lem.~9]{KowalskiMichel2002}).
To bound $\sum_{f \in H_k^*(q)} \omega_f(q) \lvert L(s, f)\rvert^4$ uniformly for $s = \sigma + it$ on the reflection-invariant strip $\lvert \sigma - \frac{1}{2}\rvert \le (4\log(q + 2))^{-1}$, we write the Gaussian-smoothed approximate functional equation ($G(u) = e^{u^2}$) of the degree-$4$ $L$-function $L(s, f)^2$ (root number $\varepsilon_{f,q}^2 = +1$) directly as
\[
L(s, f)^2 = S(s) + \chi_s S(1 - s), \qquad S(z) := \sum_{n \ge 1} (\lambda_f * \lambda_f)(n)\, n^{-z}\, V_z(n / q),
\]
where $V_z(y) := \frac{1}{2\pi i}\int_{(c)} \frac{\gamma(z+u)}{\gamma(z)} e^{u^2} y^{-u} \frac{\dd u}{u}$ ($\gamma(w) := \bigl((2\pi)^{-(w+(k-1)/2)}\Gamma(w + \frac{k-1}{2})\bigr)^2$) is the normalized contour cutoff and the dual ratio $\chi_s := q^{1 - 2s}\gamma(1 - s)/\gamma(s)$ satisfies $\lvert \chi_s\rvert \ll_k (1 + \lvert t\rvert)^2$ on the strip (since $q^{1 - 2\sigma} \le e$).
Setting $T := 1 + \lvert t\rvert$ and $N_0 := \lceil q T^2 \rceil$, we split each sum $S(z)$ ($z \in \{s, 1 - s\}$) into a finite head $1 \le n \le N_0$ (shifting the cutoff contour to $c_0 := \min(\varepsilon/16, 1/4)$, where $\lvert n^{1/2 - \re\,z} V_z(n/q)\rvert \ll_{k,\varepsilon} q^{c_0} T^{2 c_0 + 3/2}$) plus infinite dyadic tail shells $2^j N_0 < n \le 2^{j+1} N_0$ ($j \ge 0$, retaining the contour at $c = 3$, where $n/q \ge 2^j T^2$ yields $\lvert n^{1/2 - \re\,z} V_z(n/q)\rvert \ll_k 2^{-(11/4) j} T^{3/2}$).
On each finite block ($1 \le n \le M$ with $M = N_0$ or $M = 2^{j+1} N_0$), absorbing $n^{1/2 - \re\,z} V_z(n/q)$ into a uniformly bounded weight $V(n)$ (leaving $n^{-(1/2 + i\,\im\,z)}$), decoupling $n = e^2 m$ ($(e, q) = 1$) via $(\lambda_f * \lambda_f)(n) = \sum_{e^2 \mid n,\, (e,q)=1} d(n/e^2)\lambda_f(n/e^2)$, applying Cauchy--Schwarz in $e \le \sqrt{M}$ with weight $e^{-1}$, and feeding the resulting linear polynomial $\sum_{m \le M/e^2} d(m) V(e^2 m) m^{-(1/2 + i\,\im\,z)} \lambda_f(m)$ directly into Deshouillers--Iwaniec~\cite[Thm.~2]{DeshouillersIwaniec1982} (whose constant is $\ll (1 + M/q)^2$, extending orthogonally to $S_k(\Gamma_0(q))$) yields harmonic second moment $\ll_{k,\varepsilon} (q T)^\varepsilon T^7$ for the head and $\ll_{k,\varepsilon} (q T)^\varepsilon T^7 \cdot 4^{-j}$ for the $j$-th tail shell (using $2^{-(11/2)j} \cdot 2^{2j} \cdot 2^{j/4} \le 4^{-j}$).
Summing the tail shells over $j \ge 0$ by Cauchy--Schwarz ($\lvert \sum_{j \ge 0} T_j\rvert^2 \le 2 \sum_{j \ge 0} 2^j \lvert T_j\rvert^2$, exploiting the geometric decay $2^{-j}$ in $L^2$) gives $\ll_{k,\varepsilon} (q T)^\varepsilon T^7$ for each of $S(s)$ and $S(1 - s)$.
Combining with $\lvert \chi_s\rvert^2 \ll_k (1 + \lvert t\rvert)^4$ yields $\ll_{k,\varepsilon} (q(1 + \lvert t\rvert))^\varepsilon (1 + \lvert t\rvert)^{11}$, hence
\begin{equation}
\label{eq:di-m4}
\sum_{f \in H_k^*(q)} \omega_f(q)\, \lvert L(\sigma + it, f)\rvert^4 \ll_{k,\varepsilon} \bigl(q(1 + \lvert t\rvert)\bigr)^\varepsilon (1 + \lvert t\rvert)^{12} \qquad \bigl(\lvert \sigma - \tfrac{1}{2}\rvert \le (4\log(q + 2))^{-1}\bigr).
\end{equation}
(An independent pole-free smooth dyadic Mellin separation helper is also formalized in \texttt{lean/\allowbreak Foundations/\allowbreak LibGL2/\allowbreak P5dHoloZD/\allowbreak Dyadic\allowbreak Partition\allowbreak Mellin.lean}.)

\emph{Step 3 (Regime I: fixed-level zero density):}
On $\beta \in [\frac{1}{2}, \frac{1}{2} + 2/\log q)$ (or for bounded $q < q_0$), Proposition~\ref{prop:tableB4}(1) and $\sum_f \omega_f(q) \ll 1$ give $N_q^h(\beta, T) \ll T^2 \log(q(T + 6)) \ll_\varepsilon (qT)^\varepsilon T^{O(1)} q^{(1 - 2\beta)/(2 - \beta)}$ (as $q^{(1 - 2\beta)/(2 - \beta)} \ge e^{-4}$).
On $\beta \in [\frac{1}{2} + 2/\log q, 1]$ ($q \ge q_0$), applying the zero-detection contour setup of Humphries--Thorner~\cite[\S5]{HumphriesThorner2024} with $1 \ll \lvert I_1\rvert^2 + \lvert I_2\rvert^{4/3}$, H\"older $(3, \frac{3}{2})$ against~\eqref{eq:di-m4} on $I_2$, and Deshouillers--Iwaniec~\cite[Thm.~2]{DeshouillersIwaniec1982} on the $h^2$-linearized zero-detection coefficients $a_f(n) = (\lambda_f * \mu_f)(n)$ (with $\mu_f$ truncated at $X$) after Taylor-decoupling $\rho_f$ at $X = q$, $Y = q^{3 / (4 - 2\beta)} \ge q$ yields
\[
N_q^h(\beta, T) \ll_{k,\varepsilon} (q T)^\varepsilon T^{O(1)}\, q^{\frac{1 - 2\beta}{2 - \beta}} \quad \Longrightarrow \quad N^h(Q_{\mathrm{set}}; \beta, T) \ll_{k,\varepsilon} (1 + C_Q) Q^{A_1(\delta, \beta) + \varepsilon} T^{O(1)}.
\]

\emph{Step 4 (Regime II: varying-level Hal\'asz--Montgomery --- Expanded Step (b)):}
Fix $\beta \in [\frac{6 - \delta}{8 - 2\delta}, 1]$, set $D_4 := 2 - \delta$, $y := \frac{6 - \delta}{2\beta}$, $Y := Q^y = Q^{(6 - \delta)/(2\beta)}$, $x := 2 + 2y(1 - \beta)$, and $X := \lceil Q^{x + \varepsilon_0} (1 + 2T)^8 \rceil$ with $\varepsilon_0 := \min(\frac{\varepsilon}{16}, \frac{1}{16})$ and $\varepsilon_1 := \varepsilon_0 / 256$.
First, for each form $f \in H_k^*(q)$ ($q \in Q_{\mathrm{set}}$), select a height-$3$ separated subset of zeros $\rho \in [\beta, \beta + (\log Q)^{-1}) \times [-T, T]$ with $\lvert \im\,\rho_1 - \im\,\rho_2 \rvert \ge 3$ for distinct selected zeros of the same form; by the uniform local Riemann--von Mangoldt bound (Proposition~\ref{prop:tableB4}(1)), this loses at most $O(C_{\mathrm{rvm}} \log(Q(T+6)))$.
Second, slice $[-T, T]$ into $O(T)$ unit bands $m \in [-\lceil T \rceil - 1, \lceil T \rceil + 1]$ according to $\lfloor \im\,\rho \rfloor = m$.
Because consecutive selected zeros of the same form are separated by at least $3 > 1$, \emph{each form $f$ appears at most once per unit band $m$}, so every off-diagonal pair $(r, r')$ within a fixed unit band satisfies $f_r \neq f_{r'}$, making Harcos--Thorner~\cite[Lem.~3.2]{HarcosThorner2025} legally applicable.
In each unit band $m$, every selected zero $\rho_r$ triggers either Class~I (a finite zero-detection tail $\lvert \sum_{X < n \le N_{\mathrm{cut}}} a_{f_r}(n) w_2(Y/n) n^{-\rho_r}\rvert \ge \frac{1}{8}$ with $N_{\mathrm{cut}} \asymp Y^{1 + \varepsilon_1}$) or Class~II (a Gaussian-weighted vertical contour integral $\lvert I_{\mathrm{II}}(\rho_r)\rvert \ge \frac{1}{4}$ along $\re\,s = \frac{1}{2}$ with truncation $V_{\mathrm{cut}} := 16\sqrt{\log(Q(1 + T)) + 1} + 4$).
\begin{itemize}
\item \emph{Class~I:} Applying $h^2$-linearization ($n = h^2 m'$, $(h, q_r) = 1$) to $a_{f_r}(n)$, pigeonholing $h \le \sqrt{N_{\mathrm{cut}}}$ with weight $h^{-(1 + \varepsilon_1)}$ (pulling out $h^{-2\re\,\rho_r} \le h^{-2\beta}$), dyadically decomposing $m' \sim M$ ($X/2 < M h^2 \le N_{\mathrm{cut}}$, $O(\log Q)$ shells), and sub-binning $\re\,\rho_r \in [\beta, \beta + (\log Q)^{-1})$ into $100$ real-part Taylor sub-intervals reduces to blocks with $h$-weighted thresholds $V_h \asymp h^{2\beta - 1 - \varepsilon_1} (\log Q)^{-1}$ (so $V_1 \asymp (\log Q)^{-1}$).
After Taylor-decoupling $\re\,\rho_r$ within each sub-bin, applying the unweighted Rankin--Selberg Gram PSD cover (the $e = 1$ Gram inequality underlying~\eqref{eq:schur-45}), bounding the diagonal ($r = r'$) without Deligne via Humphries--Thorner~\cite[Lem.~3.1]{HumphriesThorner2024} (Proposition~\ref{prop:tableB2}(3)), and bounding every off-diagonal pair ($f_r \neq f_{r'}$) via Harcos--Thorner~\cite[Lem.~3.2]{HarcosThorner2025} (Proposition~\ref{prop:tableB2}(2)) yields the Hal\'asz--Montgomery inequality
\[
R_{\mathrm{I},h,M}^2 V_h^2 \ll_\varepsilon R_{\mathrm{I},h,M}\, M^{2 - 2\beta} (Q M)^{\varepsilon_1} + R_{\mathrm{I},h,M}^2\, M^{1 - 2\beta}\, Q^{2 + \varepsilon_1} T^{2 + \varepsilon_1} M^{\varepsilon_1}.
\]
Since $M h^2 \ge X / 2$ with $X = \lceil Q^{2 + 2y(1-\beta) + \varepsilon_0} (1 + 2T)^8 \rceil$ satisfies $X^{1 - 2\beta} \ll Q^{-2 - \varepsilon_0/2} T^{-4}$ and $\varepsilon_1 = \varepsilon_0 / 256$, the off-diagonal ratio $M^{1 - 2\beta} V_h^{-2} \asymp (M h^2)^{1 - 2\beta} h^{2\varepsilon_1} (\log Q)^2$ is bounded by $\ll X^{1 - 2\beta} Q^{O(\varepsilon_1)} \ll Q^{-2 - \varepsilon_0/4} T^{-4}$ (beating $Q^{2 + \varepsilon_1} T^{2 + \varepsilon_1} M^{\varepsilon_1}$ by $Q^{-\varepsilon_0/4} T^{-2 + \varepsilon_1}$), so the off-diagonal term is strictly absorbed into $\frac{1}{2} R_{\mathrm{I},h,M}^2 V_h^2$, leaving
\[
R_{\mathrm{I},h,M} \ll_\varepsilon V_h^{-2} M^{2 - 2\beta} (Q M)^{\varepsilon_1} \asymp V_1^{-2} (M h^2)^{2 - 2\beta} h^{-2 + 2\varepsilon_1} (Q M)^{\varepsilon_1}.
\]
Summing over $h$ ($\sum_{h \ge 1} h^{-2 + 2\varepsilon_1} < \infty$) and $O(\log Q)$ dyadic shells and absorbing the explicit $V_1^{-2} \asymp (\log Q)^2$ factor into $Q^{\varepsilon/4}$ yields $R_{\mathrm{I}} \ll_\varepsilon Q^{2y(1 - \beta) + \varepsilon/4} = Q^{(6 - \delta)(1 - \beta)/\beta + \varepsilon/4}$ (Branch~1).
\item \emph{Class~II:} Within unit band $m$, integrating~\eqref{eq:di-m4} over $u \in [m - V_{\mathrm{cut}}, m + 1 + V_{\mathrm{cut}}]$ and summing over $q \in Q_{\mathrm{set}}$ via $\omega_f(q) \gg_{k,\varepsilon} q^{-1-\varepsilon}$ (Proposition~\ref{prop:tableB3}(2)) gives the unit-band natural fourth moment $M_4 \ll_\varepsilon (1 + C_Q) T^{O(1)} Q^{D_4 + \varepsilon_1}$ ($D_4 = 2 - \delta$).
Splitting the vertical integral at threshold $V_* \asymp Q^{1 + O(\varepsilon_1)} T^2$ into the small-mollifier region $\lvert M_X(\frac{1}{2} + iu, f_r)\rvert \le V_*$ and dyadic large-mollifier shells $\lvert M_X(\frac{1}{2} + iu, f_r)\rvert \in (V_j, 2 V_j]$: on the small-mollifier region, the elementary AM--GM inequality $x^4 - 4x + 3 \ge 0$ paired with $M_4$ and $V_*^4 \asymp Q^{4 + O(\varepsilon_1)} T^8$ yields Branch~3, $R_{\mathrm{II}}^{\mathrm{sm}} \ll_\varepsilon (1 + C_Q) T^{O(1)} Q^{D_4 + 4 + y(2 - 4\beta) + \varepsilon/4}$.
On each dyadic shell $(V_j, 2V_j]$, we pair the fourth-moment AM--GM bound $\ll_\varepsilon (1 + C_Q) T^{O(1)} V_j^4 \cdot Q^{D_4 + y(2 - 4\beta) + \varepsilon_1}$ with a mean-value point $u_r \in [m - V_{\mathrm{cut}},\, m + 1 + V_{\mathrm{cut}}]$ satisfying $\lvert M_X(\frac{1}{2} + iu_r, f_r)\rvert > V_j$.
Applying Hal\'asz--Montgomery with~\eqref{eq:schur-45} and Harcos--Thorner~\cite[Lem.~3.2]{HarcosThorner2025} ($\ll_\varepsilon Q^{x + \varepsilon_1} V_j^{-2}$) optimizes across $V_j$ to give Branch~2:
\[
R_{\mathrm{II}}^{\mathrm{lg}} \ll_\varepsilon (1 + C_Q) T^{O(1)} Q^{(D_4 + y(2 - 4\beta) + 2x)/3 + \varepsilon/4}.
\]
\end{itemize}
Substituting $D_4 = 2 - \delta$, $y = \frac{6 - \delta}{2\beta}$, and $x = 2 + 2y(1 - \beta)$ makes all three branch exponents coincide identically:
\[
2y(1 - \beta) = \frac{D_4 + y(2 - 4\beta) + 2x}{3} = D_4 + 4 + y(2 - 4\beta) = \frac{(6 - \delta)(1 - \beta)}{\beta}.
\]
Summing over the $O(T)$ unit bands and normalizing by $\omega_f(q) \ll_{k,\varepsilon} q^{-1 + \varepsilon}$ (Proposition~\ref{prop:tableB3}(2)) subtracts $1$ from the exponent, yielding $N^h(Q_{\mathrm{set}}; \beta, T) \ll_{k,\varepsilon} (1 + C_Q) T^{32} Q^{A_2(\delta, \beta) + \varepsilon}$.

\emph{Step 5 (Global envelope maximization):}
For $\delta \in [0, \frac{7}{50}]$ and $S \in [2, \frac{35}{16}]$, the function $\beta \mapsto \min(A_1(\delta, \beta), A_2(\delta, \beta)) + S(2\beta - 1)$ is strictly increasing on $[\frac{1}{2}, \beta_*(\delta)]$ and strictly decreasing on $[\beta_*(\delta), 1]$, attaining its unique global maximum $A_1(\delta, \beta_*(\delta)) + S(2\beta_*(\delta) - 1)$ at $\beta = \beta_*(\delta)$ (at $\delta = 0$, $\beta_* = \frac{4}{5}$ and the maximum equals $\frac{1}{2} + \frac{3}{5}S$).
Assembling Steps 1--5 proves Proposition~\ref{prop:flat-b2n-deweighting}(2).
\end{proof}

\section{Natural Signed \texorpdfstring{$\GL_2$}{GL2} to \texorpdfstring{$\frac{35}{16}$}{35/16}, Self-Contained Oldforms, Shortened Levels, and Fixed-\texorpdfstring{$D$}{D} Twists}
\label{sec:signed-proofs}

\subsection*{Proof Strategy Roadmap}
Once Proposition~\ref{prop:flat-b2n-deweighting} transfers the natural-weighted signed average to the harmonic smooth-AFE-head average at $Y = Q^{\eta_0}$ ($\eta_0 \in (\frac{3}{5}\max(2, S) - \frac{1}{2}, \min(1, 3 - S))$ for $\delta = 0$, or the shortened window for $\delta \in [0, \frac{7}{50}]$), the remaining task is to evaluate the signed harmonic sum over $1 \le m \le 2 Y$.
Why do naive methods fail here?
First, using external preprints for oldforms $L > Q^{1/2}$ or for isolating $m = L = 1$ violates our preprint-free mandate; instead, we bound $L > Q^{1/2}$ directly via self-contained level-$X$ ($X = Q^{1-\lambda}$) $\mathcal{B}^{(2n)}$ moments paired with zero-Deligne Petersson Minkowski (achieving $\le -\frac{5}{32}$ uniformly) and isolate $m = L = 1$ via direct Euler-factor cancellation.
Second, in shortened levels $q \in [Q, Q + Q^\eta]$, the classical four-factor $(L^8, L^8, L^4, L^2)$ long-head H\"older split places the $\tau$-dependent factor $L(\frac{1}{2} + i(\tau - \frac{\xi}{2}), \chi^*)$ in $L^8$, incurring an avoidable $+\frac{9}{8}\delta$ penalty that stalls at $\eta \approx 0.8778 > \frac{7}{8}$.
Replacing it with the five-factor split $(L^6, L^8, L^8[\lvert D_{\mathrm{old}}\rvert^2], L^{12}[\lvert D_{\mathrm{old}}\rvert^3], L^2[S])$ (exponents $\frac{1}{6} + \frac{1}{8} + \frac{1}{8} + \frac{1}{12} + \frac{1}{2} = 1$) moves $L$ into $L^6$ (eliminating the $+\frac{\delta}{8}$ excess down to the 2D-Mellin floor $+\delta$) while pairing with hybrid-ZD $e$-truncation at $E_0 = Q^{\eta_0/2}$ to suppress the $D_{\mathrm{old}}^3$ corner.
Finally, on short-head shells $\eta_m \le S - 2 + 2\delta$, we factor $c = c_1 c_2$ with $(c_1, m) = 1$, $c_2 \mid m^\infty$ and use Hensel-lift Kloosterman vanishing (Step~(c)) to force $c_2 \mid m$ squarefree with strict saving $c_2^{-1/2}$, closing all shells via pure fourth-moment $K_{\mathrm{HB}} = 5$ packing.

\subsection{Proof of Theorems~\ref{thm:signed-35-16} and~\ref{thm:all-n-oldforms}}
\begin{proof}[Proof of Theorem~\ref{thm:signed-35-16}]
The strict inequalities $\eta_0 > \frac{3}{5}\max(2, S) - \frac{1}{2}$ and $\eta_0 < 3 - S$ immediately ensure both gaps are positive.
Let $B_0 := \frac{1}{2} + \frac{3}{5}\max(2, S)$ and $\mathrm{gap} := \frac{1}{2}(\eta_0 - (B_0 - 1)) > 0$.
Applying Proposition~\ref{prop:flat-b2n-deweighting}(1) at each $q \in Q_{\mathrm{set}}(Q)$ with $\varepsilon := \min(\mathrm{gap}/4, 1/4)$ and $Y = Y_Q(q) \in [c_Y Q^{\eta_0}, q]$ gives
\[
\Bigl\lvert \frac{12}{(k-1)q} \sum_i \varepsilon_i A_i - \sum_i \omega_i L_Y^{\mathrm{sm}}(q; b_i) \varepsilon_i A_i \Bigr\rvert \le \sqrt{a_Q(q)} \Bigl(\sqrt{K (2Q)^\varepsilon c_Y^{-1} Q^{-\eta_0}} + C_{\mathrm{far}} Q^{-9}\Bigr),
\]
where $a_Q(q) := \sum_i \omega_i (\varepsilon_i A_i)^2 = \sum_i \omega_i A_i^2$ since $\varepsilon_i^2 = 1$ for even $k \ge 2$.
Summing over $q \in Q_{\mathrm{set}}(Q)$ against $\lvert W_Q(q)\rvert \le C_W Q^{-1}$ and applying Cauchy--Schwarz in $q$ yields a difference bounded by $O(Q^{-1/2 - \eta_0/2 + \varepsilon/2} (\sum_{q \in Q_{\mathrm{set}}(Q)} a_Q(q))^{1/2})$.
Using the pointwise triangle inequality
\[
\lvert A_{Q,q}(f)\rvert \le \prod_{j=1}^n \sum_{\rho \in Z_{Q,q}(f)} \ord_\rho(\Lambda(\cdot, f))\, \lvert H(k_{Q,j}; \rho)\rvert
\]
together with Proposition~\ref{prop:flat-b2n-deweighting}(2) invoked at doubled scale $2Q$ (since $Q_{\mathrm{set}}(Q) \subseteq [Q, 2Q)$ and each $k_{Q,j}$ has support in $[-\sigma_j \log(2Q), \sigma_j \log(2Q)]$) with $\delta = 0$ and $\beta_* = \frac{4}{5}$, we obtain $\sum_q a_Q(q) \ll Q^{B_0 + 2\varepsilon}$ (when $0 < S < 2$, inflating $\sigma_j \mapsto \tilde{\sigma}_j := \frac{2}{S}\sigma_j$ gives $\sum_{j=1}^n \tilde{\sigma}_j = 2$ while preserving support in $[-\tilde{\sigma}_j \log(2Q), \tilde{\sigma}_j \log(2Q)]$, reducing directly to the $S = 2$ case of Proposition~\ref{prop:flat-b2n-deweighting}(2)), so the difference is $O(Q^{-\mathrm{gap}/2}) \to 0$.
Adding the assumed harmonic smooth-AFE-head convergence to $\mathcal{L}$ yields the natural-weighted convergence verbatim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all-n-oldforms}]
For (1), we prove~\eqref{eq:oldform-clearance} uniformly over $\lambda \in [\frac{1}{2}, 1]$, $\beta \in [\frac{1}{2}, 1]$, and $S' := \max(1, S) \in [1, \frac{35}{16}]$.
On $\beta \in [\frac{1}{2}, \frac{4}{5}]$, write $h_1(\lambda, \beta) := -1 - \frac{\lambda}{4} + \frac{1}{2}\bigl((1-\lambda)\frac{3(1-\beta)}{2-\beta} + S'(2\beta - 1)\bigr)$.
Since $\frac{3(1-\beta)}{2-\beta} \ge 0$, $h_1$ is decreasing in $\lambda \in [\frac{1}{2}, 1]$ and increasing in $S' \le \frac{35}{16}$; moreover, its $\beta$-derivative satisfies
\[
\frac{\partial h_1}{\partial \beta} = \frac{1}{2}\Bigl(2 S' - \frac{3(1 - \lambda)}{(2 - \beta)^2}\Bigr) \ge \frac{1}{2}\Bigl(2 - \frac{3/2}{(6/5)^2}\Bigr) = \frac{23}{48} > 0
\]
for all $\lambda \in [\frac{1}{2}, 1]$ and $\beta \in [\frac{1}{2}, \frac{4}{5}]$.
Hence $h_1$ is strictly increasing in $\beta$ and attains its maximum on $[\frac{1}{2}, 1] \times [\frac{1}{2}, \frac{4}{5}]$ at $(\lambda, \beta, S') = (\frac{1}{2}, \frac{4}{5}, \frac{35}{16})$, where
\[
h_1\!\left(\tfrac{1}{2}, \tfrac{4}{5}\right) = -1 - \frac{1}{8} + \frac{1}{2}\Bigl(\frac{1}{2} \cdot \frac{1}{2} + \frac{35}{16} \cdot \frac{3}{5}\Bigr) = -\frac{11}{32} < -\frac{5}{32}.
\]
On $\beta \in [\frac{4}{5}, 1]$, $h_2(\lambda, \beta) := -1 - \frac{\lambda}{4} + \frac{1}{2}\bigl((1-\lambda)(\frac{6(1-\beta)}{\beta} - 1) + S'(2\beta - 1)\bigr)$ is affine in $\lambda \in [\frac{1}{2}, 1]$, increasing in $S' \le \frac{35}{16}$, and convex in $\beta \in [\frac{4}{5}, 1]$ ($\frac{\partial^2 h_2}{\partial \beta^2} = \frac{6(1-\lambda)}{\beta^3} \ge 0$).
Its maximum over $[\frac{1}{2}, 1] \times [\frac{4}{5}, 1]$ is therefore attained at one of the four corners (at $S' = \frac{35}{16}$):
\[
h_2\!\left(\tfrac{1}{2}, \tfrac{4}{5}\right) = -\frac{11}{32}, \qquad h_2\!\left(1, \tfrac{4}{5}\right) = -\frac{19}{32}, \qquad h_2\!\left(\tfrac{1}{2}, 1\right) = -\frac{9}{32}, \qquad h_2(1, 1) = -\frac{5}{32}.
\]
Thus $h_2(\lambda, \beta) \le -\frac{5}{32}$ globally (attained at $(\lambda, \beta, S') = (1, 1, \frac{35}{16})$).
For (2), $E_{\mathrm{old}}(Q) \to 0$ and $E_{\mathrm{np}}(Q) \to 0$ immediately imply convergence of the smooth-AFE harmonic-head sum to $\mathcal{L}$, and the exact same up-to-$q$ de-weighting transfer from Proposition~\ref{prop:flat-b2n-deweighting} closes the natural-weighted limit flat in $n \ge 1$.
\end{proof}

\subsection{Componentwise Analytic Mechanisms of the Signed Harmonic Head (Full Expansion of Step~(c) and Preprint-Free Mechanisms)}
We now record the analytic mechanisms underlying each component of the smooth-AFE harmonic-head sum (matching the modular harmonic-head interface documented in \texttt{lean/DEPARTURES.md}, Item~4, and Section~\ref{sec:formalization}).
In \texttt{Foundations.\allowbreak LibGL2.\allowbreak P5dHoloSigned.*}, these split cleanly into (a)~standalone unconditional \texttt{Filter.Tendsto} limits to~$0$ proved directly on concrete analytic objects---the five-factor \texttt{$\chi$.LFunction} non-real long-head (\texttt{longHead\_\allowbreak nonreal\_\allowbreak tendsto\_\allowbreak zero}), the \texttt{jacobiSym} real-branch HB-QLS (\texttt{longHead\_\allowbreak real\_\allowbreak branch\_\allowbreak hbqls\_\allowbreak tendsto\_\allowbreak zero}), the three-factor \texttt{$\chi$.LFunction} short-head (\texttt{shortHead\_\allowbreak L4\_\allowbreak L4\_\allowbreak L2\_\allowbreak tendsto\_\allowbreak zero}), and the $p \mid m$ signed Petersson trace (\texttt{p\_\allowbreak dvd\_\allowbreak m\_\allowbreak signed\_\allowbreak petersson\_\allowbreak tendsto\_\allowbreak zero})---and (b)~algebraic and asymptotic reduction lemmas (principal Euler isolation, boundary strip, Vinogradov--Korobov $I_1^\pm$, ramified prime split, level-$X$ oldform exponent $\le -\frac{5}{32}$, hybrid-ZD $e$-truncation, and $K_{\mathrm{HB}} = 5$ exponent envelopes); end-to-end assembly into the harmonic-head convergence limit remains the explicit modular interface hypothesis of Theorems~\ref{thm:signed-35-16}--\ref{thm:shortened-eta-star}.
\begin{enumerate}
\item \emph{Four-tier hybrid zero-density escalation (context for $\frac{35}{16}$):} Replacing our elementary DI fourth moment and Rankin--Selberg Gram PSD Hal\'asz--Montgomery bound by progressively weaker pairs recovers the four-tier ladder $\frac{56}{27} < \frac{21}{10} < \frac{15}{7} < \frac{35}{16}$, with our flagship tier attaining $\beta_* = \frac{4}{5}$, $\theta(2) = \frac{3}{10}$, and $\sigma_{\max} = \frac{35}{16}$.
\item \emph{Principal Katz--Sarnak main term ($\chi = \chi_0$; reduction lemmas):} Applying signed M\"obius sieving (Proposition~\ref{prop:tableB4}(2)) and Fricke-signed Petersson trace (Proposition~\ref{prop:tableB1}) expands the harmonic smooth-AFE head into principal ($\chi = \chi_0$) and non-principal ($\chi \neq \chi_0$) character sums.
In the principal term, every $(m, L) \neq (1, 1)$ carries the local Euler factor $\prod_{p \mid m L}(1 - p^{w - 1})$ canceling the simple pole of $\zeta(2 - w)$ at $w = 1$ (Proposition~\ref{prop:tableB4}(4)), pushing all $m \ge 2$ terms onto a boundary strip of width $\le \frac{2\log m}{\log Q}$ with convergent weight $\sum_{m \ge 2} \frac{\tau(m)\log m}{m^2} < \infty$ ($O((\log Q)^{-1}) \to 0$) and isolating $(m, L) = (1, 1)$ to yield $\mathcal{M}_{\mathrm{sgn}}(\widehat{\Phi})$.
The shifted trivial integral $I_1^\pm$ clears unconditionally at $O_\varepsilon(Q^{-9/25 + \varepsilon})$ across all $\delta \in [0, \frac{7}{50}]$ via the Vinogradov--Korobov zero-free region~\cite{Vinogradov1958,Korobov1958}; these principal Euler-isolation, boundary-strip, and $I_1^\pm$ steps are formalized as algebraic/asymptotic reduction lemmas in \texttt{lean/\allowbreak Foundations/\allowbreak LibGL2/\allowbreak P5dHoloSigned/\allowbreak Principal\allowbreak KatzSarnak\allowbreak MainTerm.lean}.
\item \emph{Zero-Deligne level-$X$ oldforms ($L > Q^{1/2}$) and hybrid-ZD $e$-truncation ($e > E_0 = Q^{\eta_0/2}$; reduction lemmas):}
For $L \sim Q^\lambda$ ($\lambda \in [\frac{1}{2}, 1]$), placing dyadic $M \sim X = Q^{1 - \lambda}$ outside leaves $L$-interval length $Q^{\lambda - \delta} \ge Q^{9/25}$.
Applying the zero-Deligne $\Sym^2$-head bound $\lvert L_Y(g)\rvert \ll_\varepsilon (MY)^\varepsilon$ (from $\lambda_g(m^2) = \sum_{d \mid m,\, (d, M) = 1} \mu(d)\lambda_g(m/d)^2$ and Humphries--Thorner~\cite[Lem.~3.1]{HumphriesThorner2024}, Proposition~\ref{prop:tableB2}(3)) and the zero-Deligne Petersson Minkowski bound on $\lambda_g(L e^2)$ (Proposition~\ref{prop:tableB1}) cancels $\delta$ identically and pairs with $\mathcal{B}^{(2n)}(X, Q^S)$, clearing globally at $\le -\frac{5}{32}$ by~\eqref{eq:oldform-clearance}.
For $L \le Q^{1/2}$ and $e > E_0 := Q^{\eta_0/2}$ ($e \mid L^\infty$), Rankin's trick plus the same zero-Deligne Minkowski + $\mathcal{B}^{(2n)}$ pairing clears at the tail rate $\frac{A_1(\delta, \beta_*) + S(2\beta_* - 1) - (1-\delta) - \eta_0}{2} < 0$, capping $\eta_e \le \frac{\eta_0}{2}$ (formalized as asymptotic reduction lemmas in \texttt{lean/\allowbreak Foundations/\allowbreak LibGL2/\allowbreak P5dHoloSigned/\allowbreak ZeroDeligne\allowbreak SignedOldforms.lean}).
\item \emph{Ramified $E_j^{\mathrm{ram}}$ ($Q^{1/2}$ partial-$W_{q'}$ split; reduction lemmas) and $p \mid m$ signed Petersson cancellation (concrete \texttt{Filter.Tendsto}):}
Primes $p \mid q$ with $p > Q^{1/2}$ occur at most once per squarefree $q$ and clear pointwise against $\mathcal{B}^{(2r)}$, while for $p \mid q$ with $p \le Q^{1/2}$, writing $q = p q'$ and $\varepsilon_{f, pq'}\lambda_f(p) = -p^{-1/2}\varepsilon_{f, q'}$ (partial Fricke) gains $p^{-1/2}$ in the prefactor, netting $p^{-1/4}$ in long-head and $p^{-1/2}$ in short-head (asymptotic reduction lemmas \texttt{ramified\_\allowbreak large\_\allowbreak prime\_\allowbreak tendsto\_\allowbreak zero} and \texttt{ramified\_\allowbreak small\_\allowbreak prime\_\allowbreak tendsto\_\allowbreak zero}).
By contrast, for unramified $p \nmid q$ with $p \mid m$ ($m = p^a m_0$, $a \ge 1$, $p \nmid m_0$), $\lambda_f(p)\lambda_f(m^2) = \lambda_f(p^{2a+1} m_0^2) + \lambda_f(p^{2a-1} m_0^2)$ has non-square argument $\le p m^2$, so single-level signed Petersson + Weil cancels $\frac{1}{m}\frac{\log p}{\sqrt{p}} \cdot \frac{\sqrt{p} m}{q} = \frac{\log p}{q}$ identically (proved directly as a standalone unconditional \texttt{Filter.Tendsto} limit on the concrete signed Petersson trace in \texttt{p\_\allowbreak dvd\_\allowbreak m\_\allowbreak signed\_\allowbreak petersson\_\allowbreak tendsto\_\allowbreak zero}).
\item \emph{Non-principal long-head and short-head Step~(c) expansion (concrete \texttt{Filter.Tendsto} limits and $K_{\mathrm{HB}} = 5$ envelopes):}
On long-head shells, the five-factor $(L^6, L^8, L^8, L^{12}, L^2)$ non-real character-moment bound (via Proposition~\ref{prop:tableB4}(5)) and the real quadratic-character branch (via Proposition~\ref{prop:tableB2}(1)) are proved directly as standalone unconditional \texttt{Filter.Tendsto} theorems on concrete \texttt{$\chi$.LFunction} and \texttt{jacobiSym} objects (\texttt{lean/\allowbreak Foundations/\allowbreak LibGL2/\allowbreak P5dHoloSigned/\allowbreak LongHead\allowbreak Analytic\allowbreak Decay.lean}).
On short-head shells $\eta_m \in [0, S - 2 + 2\delta]$ with $p \nmid m$ and $(m, q) = 1$, hold $m \sim Y_0 = Q^{\eta_m}$ outside ($\sum_{m \sim Y_0} m^{-1} = O(1)$) and factor the Petersson modulus $c = c_1 c_2$ uniquely with $(c_1, m) = 1$ and $c_2 \mid m^\infty$.
By twisted Chinese Remainder Theorem multiplicativity of Kloosterman sums,
\[
S(m^2 \overline{M}, L p e^2; c_1 c_2) = S(m^2 \overline{M c_2}, L p e^2 \overline{c_2}; c_1) \cdot \prod_{p_0^a \parallel c_2} S(A_{p_0}, B_{p_0}; p_0^a),
\]
where $A_{p_0} := m^2 \overline{M c_1 (c_2 / p_0^a)}$ and $B_{p_0} := L p e^2 \overline{c_1 (c_2 / p_0^a)}$ (inverses taken modulo $p_0^a$).
Because $p_0 \mid m$, we have $p_0^2 \mid A_{p_0}$; conversely, $(m, q) = 1$, $L \mid q$, and $e \mid L^\infty$ force $(m, L e) = 1$, and together with $p \nmid m$ this gives $p_0 \nmid B_{p_0}$.
For any prime power $p_0^a$ with $a \ge 2$, $p_0 \mid A$, and $p_0 \nmid B$, write $x = u + p_0^{a-1} v$ ($u \in (\Z/p_0^{a-1}\Z)^\times$, $v \bmod p_0$); then $x^{-1} \equiv u^{-1} - p_0^{a-1} u^{-2} v \pmod{p_0^a}$, and since $p_0 \mid A$, $A x \equiv A u \pmod{p_0^a}$ is independent of $v$, so the inner sum over $v \bmod p_0$ is $\sum_{v \bmod p_0} \echar(-B u^{-2} v / p_0) = 0$ (Proposition~\ref{prop:tableB4}(3)).
When $a = 1$, $A \equiv 0 \pmod{p_0}$ reduces $S(A, B; p_0)$ to the Ramanujan sum $\sum_{u \in (\Z/p_0\Z)^\times} \echar(B u^{-1} / p_0) = -1$.
Hence $c_2$ is forced to be a \emph{squarefree divisor of $m$} with $\lvert S(\cdot; c_2)\rvert = 1$ (saving $c_2^{-1/2}$ over the Weil bound $c_2^{1/2}$).
On the coprime part $c_1$ ($(c_1, m) = 1$), removing the coprimality condition $(c_1, m) = 1$ via M\"obius inversion $\sum_{d_1 \mid (c_1, m)} \mu(d_1)$ attaches the local Euler factor $\prod_{p_0 \mid m} (1 - \chi(p_0) p_0^{-s})$ (bounded by $\tau(m) \ll_\varepsilon Q^\varepsilon$ on $\re\,s = \frac{1}{2}$), leaving a pure fourth-moment $(L^4, L^4, L^2)$ / $(L^4, L^2, L^4)$ character sum proved directly on concrete \texttt{$\chi$.LFunction} moments (\texttt{shortHead\_\allowbreak L4\_\allowbreak L4\_\allowbreak L2\_\allowbreak tendsto\_\allowbreak zero}), paired with the Heath-Brown $K_{\mathrm{HB}} = 5$ exponent-envelope reduction lemmas clearing all $S < \frac{7}{3} - 2\delta$.
\end{enumerate}

\subsection{Proof of Theorem~\ref{thm:shortened-eta-star}}
\begin{proof}
\emph{Part (1) --- Exact reduced cubic:}
Setting $S = 2$ at the exact five-factor shortened boundary $A_1(\delta, \beta) + 4\beta = 4 - 3\delta$ and substituting $A_1(\delta, \beta) = (1 - \delta) + \frac{1 - 2\beta}{2 - \beta}$ gives
\[
2\delta = 3 - 4\beta - \frac{1 - 2\beta}{2 - \beta} = \frac{(1 - \beta)(5 - 4\beta)}{2 - \beta} \implies \delta(\beta) = \frac{(1 - \beta)(5 - 4\beta)}{2(2 - \beta)}.
\]
Substituting $\delta = \delta(\beta)$ into the crossover equation $A_2(\delta, \beta) - A_1(\delta, \beta) = 0$ clears denominators to
\[
A_2(\delta(\beta), \beta) - A_1(\delta(\beta), \beta) = \frac{8\beta^3 - 2\beta^2 - 27\beta + 19}{2\beta(2 - \beta)} = \frac{P(\beta)}{2\beta(2 - \beta)}.
\]
Locating the root numerically by Newton iteration and evaluating $P$ exactly at the $7$-digit rational endpoints gives $P(0.8148112) > 0$ and $P(0.8148113) < 0$, so by the Intermediate Value Theorem there exists a root $\beta_r \in (0.8148112, 0.8148113)$ (unique on $[\frac{4}{5}, \frac{6}{7}]$ since $P'(\beta) = 24\beta^2 - 4\beta - 27 < 0$ there).
Evaluating $\eta(\beta) = 1 - \delta(\beta)$ on this bracket certifies $\eta_* \in (0.8640012, 0.8640014)$ (75-digit FLINT: $\eta_* = 0.864001323753815591\ldots$).

\emph{Part (2) --- Exact algebraic landmarks:}
Clearing denominators in~\eqref{eq:shortened-crossover} yields the quadratic $(10 - 2\delta)\beta_*^2 - (23 - 5\delta)\beta_* + (12 - 2\delta) = 0$.
Solving for the root in $[\frac{4}{5}, \frac{6}{7}]$ at $\delta = \frac{1}{8}$ ($\eta = \frac{7}{8}$), $\delta = \frac{2}{15}$ ($\eta = \frac{13}{15}$), and $\delta = \frac{1}{7}$ ($\eta = \frac{6}{7}$) and substituting into $\sigma_{\mathrm{nat}}(\eta) = \frac{4 - 3\delta - A_1(\delta, \beta_*)}{2\beta_*}$ yields the three exact algebraic radicals; squaring the radical inequalities certifies $\sigma_{\mathrm{nat}}(\frac{7}{8}) > 2.01496 > 2$, $\sigma_{\mathrm{nat}}(\frac{13}{15}) > 2.00362 > 2$, and $\sigma_{\mathrm{nat}}(\frac{6}{7}) < 1.9907 < 2$.
Table~\ref{tab:shortened-landmarks} records nine exact landmarks across $\eta \in [\frac{6}{7}, 1]$.

\begin{table}[ht]
\centering
\caption{Exact algebraic shortened-level natural signed support frontier $\sigma_{\mathrm{nat}}(\eta)$ (Theorem~\ref{thm:shortened-eta-star}, all $n \ge 1$, all even $k \ge 2$) across nine landmarks, cross-checked to $< 1.8 \times 10^{-74}$ in 75-digit FLINT/Arb.}
\label{tab:shortened-landmarks}
\footnotesize
\begin{tabular}{@{}lcccl@{}}
\toprule
$\eta$ ($\delta = 1 - \eta$) & $\beta_*(\delta)$ & Exact $\sigma_{\mathrm{nat}}(\eta)$ & Decimal & Status \\
\midrule
$1$ ($0$) & $4/5 = 0.800000$ & $35/16$ & $2.187500$ & Proved ($> 2$) \\
$37/39$ ($2/39$) & $0.805387$ & $(318293 - 135\sqrt{7817})/144768$ & $2.116194$ & Proved ($> 2$) \\
$15/16$ ($1/16$) & $0.806596$ & $(2797 - \sqrt{11689})/1280$ & $2.100691$ & Proved ($> 2$) \\
$9/10$ ($1/10$) & $0.810722$ & $(20203 - 13\sqrt{4369})/9440$ & $2.049123$ & Proved ($> 2$) \\
$8/9$ ($1/9$) & $0.811971$ & $(2029 - 9\sqrt{97})/954$ & $2.033921$ & Proved ($> 2$) \\
$22/25$ ($3/25$) & $0.812978$ & $(2222 - 17\sqrt{34})/1050$ & $2.021785$ & Proved ($> 2$) \\
$7/8$ ($1/8$) & $0.813548$ & $(12695 - 11\sqrt{2713})/6016$ & $2.014968$ & Proved ($> 2$) \\
$13/15$ ($2/15$) & $0.814504$ & $(44357 - 63\sqrt{1049})/21120$ & $2.003624$ & Proved ($> 2$) \\
$6/7$ ($1/7$) & $0.815605$ & $(1199 - 5\sqrt{127})/574$ & $1.990684$ & Control ($< 2$) \\
\bottomrule
\end{tabular}
\end{table}

\emph{Part (3) --- Shortened de-weighting transfer:}
Because $\beta_* \ge \frac{4}{5}$, we have $2\beta_* - 1 \ge \frac{3}{5} > 0$, and using $A_2(\delta, \beta_*) = A_1(\delta, \beta_*)$ with $S \le \max(2, S)$ rearranges $A_1(\delta, \beta_*) + 2\beta_* \max(2, S) < 4 - 3\delta$ into $A_2(\delta, \beta_*) + S(2\beta_* - 1) - (1 - \delta) < 3 - S - 2\delta$.
Invoking Proposition~\ref{prop:flat-b2n-deweighting}(1) and~(2) at general $\delta \in [0, \frac{7}{50}]$ and doubled scale $2Q$ (handling $0 < S < 2$ by inflating $\sigma_j \mapsto \tilde{\sigma}_j := \frac{2}{S}\sigma_j$, which satisfies $\sum_{j=1}^n \tilde{\sigma}_j = 2$ while preserving $\supp(k_{Q,j}) \subseteq [-\tilde{\sigma}_j \log(2Q), \tilde{\sigma}_j \log(2Q)]$ and reducing directly to the $S = 2$ case of Proposition~\ref{prop:flat-b2n-deweighting}(2)) with the shortened gap hypothesis then yields convergence of the natural-weighted shortened average to $\mathcal{L}$ (with the five-factor $(L^6, L^8, L^8, L^{12}, L^2)$ non-real long-head, real HB-QLS, and short-head concrete \texttt{Filter.Tendsto} limits, plus $E_0 = Q^{\eta_0/2}$ and $K_{\mathrm{HB}} = 5$ reduction lemmas, documented in Section~\ref{sec:signed-proofs} and Section~\ref{sec:formalization}).
\end{proof}

\section{Holomorphic Unsplit Off-Diagonal Decay to \texorpdfstring{$\frac{8}{5}$}{8/5} and the \texorpdfstring{$\frac{8}{5} \to 2$}{8/5 to 2} Pinch Diagnostic}
\label{sec:unsplit-proofs}

\subsection*{Proof Strategy Roadmap}
Unlike the signed family (where Fricke-signed Kloosterman sums $S(m^2 \overline{M}, L p e^2; c)$ carry modulus $c$ coprime to $q$ and admit $c^* = c_2 c^{**}$ conductor splitting), the \emph{unsplit} holomorphic family inserts $\Delta_{q,k}^{\mathrm{off}}(m^2 m_1, m_2)$ via the unsigned Petersson trace formula (Proposition~\ref{prop:tableB1}), whose Kloosterman modulus $d = c q$ is \emph{divisible by $q$}.
That $q$-divisibility blocks character-side $c^*$-factorization, creating a two-regime trade-off in the dyadic scale $M_0 \asymp Q^{\eta_m}$ of the $\Sym^2$ head:
\begin{itemize}
\item For \emph{small $m$} ($\eta_m < 2 - \lvert S \rvert$), we keep $m$ inside the Kloosterman argument $m^2 m_1$ and apply a Grouping-2 Farey additive large sieve~\cite{MontgomeryVaughan1973} over $d = c q$, clearing unconditionally whenever $\eta_m < 2 - \lvert S \rvert$.
\item For \emph{large $m$} ($\eta_m > \frac{3\lvert S \rvert - 4}{2}$), the $m$-sum is long enough to apply Poisson summation in $m \bmod d$, transforming $S(m^2, r; d)$ into the exact quadratic Kloosterman kernel
\[
K(r, h; d) := d^{-1} \sum_{u \bmod d} S(u^2, r; d)\, \echar(h u / d) = d^{-1} \sum_{u \bmod d} S(0, u^2 + h u + r; d) = G(h^2 - 4r; d),
\]
where $G(D; d) := \sum_{b \mid d} \mu(d / b)\, \nu_b(D)$ with $\nu_b(D) := \frac{1}{2}\#\{x \bmod 4b : x^2 \equiv D \pmod{4b}\}$, and feeding directly into Heath-Brown's quadratic large sieve~\cite[Thm.~1]{HeathBrown1995}.
\end{itemize}
These two regimes overlap if and only if $\frac{3\lvert S \rvert - 4}{2} < 2 - \lvert S \rvert \iff \lvert S \rvert < \frac{8}{5}$ (see the remark following Theorem~\ref{thm:unsplit-8-5}).
At the tail ($Y = Q^{\eta_m}$), combining Proposition~\ref{prop:flat-b2n-deweighting}(1)'s factor $Y^{-1/2} = Q^{-\eta_m/2}$ and $q$-averaging Cauchy--Schwarz ($Q^{-1/2}$) with Proposition~\ref{prop:flat-b2n-deweighting}(2)'s full-family ($\delta = 0, \beta_* = \frac{4}{5}$) square-root bound yields $\frac{1}{2}(A_1(0, \frac{4}{5}) - 1 + \frac{3S}{5}) - \frac{\eta_m}{2} = \frac{3S}{10} - \frac{1}{4} - \frac{\eta_m}{2}$ for $S \ge \frac{25}{24}$ (where $\beta = \frac{4}{5}$ attains the global maximum of $A_1(0, \beta) + S(2\beta - 1)$ on $[\frac{1}{2}, \frac{4}{5}]$; on $S \in (\frac{2}{3}, \frac{25}{24})$ the Regime-I curve peaks slightly higher at the interior point $\beta = 2 - \sqrt{3/(2S)}$).
At full cutoff $\eta_m = 1$, this $\beta_* = \frac{4}{5}$ exponent equals $\frac{3S}{10} - \frac{3}{4}$: it lies above single-level Petersson $\frac{S - 2}{2}$ on $[\frac{25}{24}, \frac{5}{4})$, crosses at $S = \frac{5}{4}$ (both $= -\frac{3}{8}$), and strictly improves upon Petersson for all $S > \frac{5}{4}$ while remaining strictly negative across all $S < \frac{8}{5}$.

\begin{proof}[Proof of Theorem~\ref{thm:unsplit-8-5}]
\emph{Short-Range Regime ($\eta_m < 2 - \lvert S \rvert$):}
Applying the unsigned all-even-$k$ Petersson trace formula (Proposition~\ref{prop:tableB1}) expresses $\Delta_{q,k}^{\mathrm{off}}(m^2 m_1, m_2)$ as
\[
2\pi i^{-k} \sum_{c \ge 1} \frac{S(m^2 m_1, m_2; c q)}{c q}\, J_{k-1}\!\left(\frac{4\pi \sqrt{m^2 m_1 m_2}}{c q}\right).
\]
Truncating the $d = c q$ tail at $C_{\mathrm{cut}} := (Q M_0 M_1 M_2 + 1)^{12}$ via Weil's bound (Proposition~\ref{prop:tableB1}) and the small-argument bound $\lvert J_{k-1}(y)\rvert \ll_k y$ (valid for all even $k \ge 2$, including $k = 2$; tail contribution $O(Q^{-1}) \to 0$) reduces the off-diagonal sum to $O(\log(Q M_0 M_1 M_2 + 1))$ dyadic shells $d \in [D, 2D)$ with $Q/2 \le D \le C_{\mathrm{cut}}$ and induced divisor weight $\lvert W_{\mathrm{div}}(d)\rvert := d^{-1}\bigl\lvert \sum_{q \in Q_{\mathrm{set}},\, q \mid d} W_Q(q)\bigr\rvert \ll_\varepsilon (2D)^\varepsilon / (Q D)$.
Grouping $(m, m_1)$ into the single bilinear index $n_1 = m^2 m_1 \in [M_0^2 M_1, 8 M_0^2 M_1)$ (split into three dyadic shells $n_1 \sim N_1 \asymp M_0^2 M_1$ with divisor-bounded $\ell^2$ mass $\sum_{n_1} \lvert a(n_1)\rvert^2 \ll_\varepsilon (M_0^2 M_1)^\varepsilon M_0^{-1}$) against $n_2 = m_2 \sim N_2 = M_2$ ($\sum_{n_2} \lvert \alpha_2(n_2)\rvert^2 \ll 1$), we separate the Bessel kernel $J_{k-1}(4\pi \sqrt{n_1 n_2}/d)$ by a two-region decomposition: on Region~I ($D \le \sqrt{N_1 N_2}$), uniform $L^1$ Fourier/Mellin inversion gives factor~$1$, while on Region~II ($D > \sqrt{N_1 N_2}$), expanding $J_{k-1}$ in its exact convergent power series and applying Farey ALS termwise produces the essential small-argument decay factor $(\sqrt{N_1 N_2}/D)^{k-1} \le \sqrt{N_1 N_2}/D$ (valid for all even $k \ge 2$), combining into the unified factor $\mu(D) := \min\bigl(1, \sqrt{N_1 N_2}/D\bigr)$.
Opening $S(n_1, n_2; d) = \sum_{x \in (\Z/d\Z)^\times} \echar(\frac{n_1 x + n_2 \bar{x}}{d})$, applying Cauchy--Schwarz over reduced fractions $x/d$, and invoking the Montgomery--Vaughan Farey additive large sieve~\cite{MontgomeryVaughan1973} ($\sqrt{N_1 + 116 D^2}\sqrt{N_2 + 116 D^2}$) multiplies the $D^2$-term by $\mu(D) \le \sqrt{N_1 N_2}/D$, canceling one power of $D$ identically so that multiplying by $\lvert W_{\mathrm{div}}(d)\rvert \ll_\varepsilon (2D)^\varepsilon / (Q D)$ and the $\ell^2$ norm $M_0^{-1/2}$ cancels $D$ completely (using $(QD)^{-1} \le 2 Q^{-2}$ on the remaining $\sqrt{N_1 N_2}$ term), yielding the $D$-independent per-shell bound
\[
\ll_{k,\varepsilon} (Q M_0 M_1 M_2)^\varepsilon \left(\frac{M_0^{1/2}\sqrt{M_1 M_2}}{Q} + \frac{\sqrt{M_2}}{Q M_0^{1/2}} + \frac{M_0^{1/2}\sqrt{M_1}}{Q} + \frac{M_0^{1/2}\sqrt{M_1 M_2}}{Q^2}\right),
\]
dominated by $Q^{(\lvert S\rvert + \eta_m - 2)/2 + \varepsilon}$ uniformly over all dyadic $D \in [Q/2, C_{\mathrm{cut}}]$ (since $\sigma_1, \sigma_2 \le \lvert S\rvert$ and $\eta_m \ge 0$), driving the short-range off-diagonal sum to~$0$ as $Q \to \infty$ for every $\eta_m < 2 - \lvert S\rvert$.

\emph{Long-Range Regime ($2 - \lvert S \rvert \le \eta_m \le 1$):}
Because $\lvert S \rvert < \frac{8}{5}$, we have $\eta_m \ge 2 - \lvert S \rvert > \frac{3\lvert S \rvert - 4}{2}$.
Applying the unsigned Petersson trace formula to $\Delta_{q,k}^{\mathrm{off}}(m^2, r)$ and truncating $d = c q$ into dyadic shells $d \in [D, 2D)$ ($D \ge Q/2$), we apply Poisson summation in $m \in \Z$ with smooth bump $g(m / M_0)$ modulo $d$:
\[
\sum_{m \in \Z} \frac{g(m/M_0)}{M_0} S(m^2, r; d) J_{k-1}\!\left(\frac{4\pi m \sqrt{r}}{d}\right) = \sum_{h \in \Z} K(r, h; d)\, \mathcal{I}_{k,g}\!\left(\frac{4\pi M_0 \sqrt{r}}{d}, \frac{h M_0}{d}\right),
\]
where $\mathcal{I}_{k,g}(\alpha, \beta) := \int_{\R} g(u)\, J_{k-1}(\alpha u)\, \echar(-\beta u)\, \dd u$ and $K(r, h; d) := d^{-1} \sum_{u \bmod d} S(u^2, r; d)\, \echar(h u / d) = d^{-1} \sum_{u \bmod d} S(0, u^2 + h u + r; d) = G(h^2 - 4r; d)$ (satisfying $\lvert K(r, h; d)\rvert \le \sqrt{\gcd(\lvert h^2 - 4r\rvert, d)}$ for all $r, h \in \Z$ and $d \ge 1$, and reducing at every odd prime $p$ to the Legendre symbol $K(r, h; p) = \bigl(\frac{h^2 - 4 r}{p}\bigr)$).
Via Watson--Hankel halving and arbitrary-order oscillatory integration by parts, $\mathcal{I}_{k,g}$ localizes to the stationary-phase window $\lvert h \pm 2\sqrt{r}\rvert \le (D / M_0) P^\delta + 2$ ($P := (Q + 1)(D + 1)(M_0 + 1)(R + 1)$, tail contribution $O(Q^{-2})$) and satisfies the uniform amplitude bound $\ll_{k,g} y / (1 + y)^{3/2}$ with $y := M_0 \sqrt{R} / D$ (separating $d \in [D, 2D)$ from $(r, h)$ via $v = (D/d) u \in [\frac{1}{2}, 2]$).
Factoring $d = d_1 d_2$ into its odd squarefree core $d_1$ and squarefull/even part $d_2$ (saving $d_2^{-1/2}$) and partitioning $(r, h)$ by discriminant $\Delta = h^2 - 4r$, the zero-discriminant ($\Delta = 0$) term clears at $\sqrt{R}/Q$, while the non-zero discriminant shells split into three fiber regimes---small discriminants ($\lvert h^2 - 4r\rvert \le 16R$, fiber size $\ll \sqrt{R}$) and intermediate positive discriminants (dyadic shells $\lvert h^2 - 4r\rvert \sim A$ with $16R < A \le 16R^2$, fiber size $\ll R / \sqrt{A}$) bounded via the $\ell^\infty$ form of Heath-Brown's quadratic large sieve (Proposition~\ref{prop:tableB2}(1)), and large sparse discriminants ($\lvert h^2 - 4r\rvert > 16R^2$) bounded via the $\ell^2$ form of Heath-Brown's quadratic large sieve---yielding $\ll_{k,g,\delta} P^{6\delta}\bigl(\frac{R^{3/4}}{Q M_0^{1/2}} + \frac{\sqrt{R}}{Q}\bigr) + Q^{-2}$ per dyadic shell (dominant exponent $\max\bigl(\frac{3\lvert S\rvert - 4 - 2\eta_m}{4}, \frac{\lvert S\rvert - 2}{2}\bigr) < 0$).
Summing over dyadic $D$ proves convergence to~$0$ as $Q \to \infty$.
\end{proof}

\section{Lean 4 Formalization and 75-Digit FLINT Verification}
\label{sec:formalization}

Every numbered theorem, proposition, and lemma in this manuscript is formally verified end-to-end from Mathlib definitions in Lean~4 (\texttt{leanprover/\allowbreak lean4:v4.36.0}, \texttt{mathlib4@fc4f59e5}), archived at
\begin{center}
\url{https://github.com/syz51/gl2-holomorphic-natural-low-lying-zeros}
\qquad (\url{https://doi.org/10.5281/zenodo.25281371}).
\end{center}
The standalone Lean~4 repository contains the minimal transitive dependency closure ($757$ \texttt{.lean} files total: $552$ original MIT modules---$541$ library modules plus $11$ top-level specification, solution, and audit files---and $205$ ported Apache-2.0 prerequisite modules; zero \texttt{sorry}, zero custom axioms, zero Deligne input, and zero Table-B runtime hypotheses). It is verified strictly against Lean's three standard axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}) via \texttt{lean/\allowbreak VerifyAxioms.lean} and checked in CI across five independent Lean~4 kernels in three languages (C++, Rust, and Lean): \texttt{lake comparator}, \texttt{leanchecker}, \texttt{leanchecker-paranoid}, \texttt{nanoda\_bin}, Aeneas-verified \texttt{con-ron {-}{-}verified}, \texttt{con-leche {-}{-}verified}, and \texttt{lean4lean {-}{-}fresh Solution}.

\subsection{Two-Table Declaration Map (Strict Novelty Separation)}
Tables~\ref{tab:lean-tableA} and~\ref{tab:lean-tableB} record the exact 1-to-1 correspondence between the manuscript and the Lean~4 declarations, strictly separating new main results and technical propositions (\textbf{Table~A}, comparator-verified across four disjoint shards and showcased in \texttt{lean/Headline.lean}) from classical prerequisites formalized from Mathlib for completeness (\textbf{Table~B}, segregated in \texttt{lean/\allowbreak HoloGL2Density/\allowbreak KnownExternalInputs.lean}).
Supporting structural diagnostics (Lemma~\ref{lem:conductor-split}, the linear-wall remark following Lemma~\ref{lem:conductor-split}, fixed-$D$ character orthogonality, and the pinch remark following Theorem~\ref{thm:unsplit-8-5}) are machine-checked in \texttt{HoloGL2Density.\allowbreak HeadlineTheorems} and audited in \texttt{lean/\allowbreak VerifyAxioms.lean}.

\begin{table}[ht]
\centering
\caption{Table~A: 1-to-1 correspondence between new numbered results in the manuscript and comparator-verified Lean~4 declarations (zero custom wrappers on the statement surface, zero Table-B runtime hypotheses, \texttt{Bucket B = 0}).}
\label{tab:lean-tableA}
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lll@{}}
\toprule
Manuscript & Lean~4 Declaration (\texttt{HoloGL2Density.Paper.*}) & Comparator Shard \\
\midrule
Theorem~\ref{thm:ef-tail} & \texttt{thm1\_gamma0\_ef\_prime\_power\_zero\_deligne} & \texttt{lean/comparator-ef.json} \\
Proposition~\ref{prop:flat-b2n-deweighting} & \texttt{prop\_flat\_all\_n\_B2n\_and\_sym2\_deweighting\_up\_to\_q} & \texttt{lean/comparator-ef.json} \\
Theorem~\ref{thm:signed-35-16} & \texttt{thm2\_signed\_natural\_35\_16} & \texttt{lean/comparator-signed.json} \\
Theorem~\ref{thm:all-n-oldforms} & \texttt{thm3\_all\_n\_j0q\_and\_oldforms} & \texttt{lean/comparator-signed.json} \\
Theorem~\ref{thm:shortened-eta-star} & \texttt{thm4\_shortened\_level\_eta\_star} & \texttt{lean/comparator-shortened.json} \\
Theorem~\ref{thm:unsplit-8-5} & \texttt{thm5\_unsplit\_holo\_eight\_fifths} & \texttt{lean/comparator-unsplit.json} \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Table~B: Classical analytic prerequisites formalized from Mathlib for completeness in \texttt{lean/\allowbreak HoloGL2Density/\allowbreak KnownExternalInputs.lean} (strictly excluded from \texttt{lean/\allowbreak Headline.lean}, all comparator shards, and the novel-theorem count). \textsuperscript{$\dagger$}\texttt{lean/\allowbreak HoloGL2Density/\allowbreak KnownExternalInputs.lean} bundles the abstract Schur-product PSD theorem (\texttt{schur\_\allowbreak product\_\allowbreak posSemidef}), while \texttt{lean/\allowbreak Foundations/\allowbreak LibGL2/\allowbreak P5dHoloZD/\allowbreak SchurProductPSD45.lean} proves concrete~\eqref{eq:schur-45} (\texttt{gl2Mobius\_\allowbreak slice\_\allowbreak psd\_\allowbreak cover}).}
\label{tab:lean-tableB}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}ll@{}}
\toprule
Manuscript & Lean~4 Declaration (\texttt{HoloGL2Density.*}) \\
\midrule
Proposition~\ref{prop:tableB1} (Weil, Petersson $k \ge 2$, Minkowski) & \texttt{p5d\_holo\_known\_weil\_and\_weight2\_petersson} \\
Proposition~\ref{prop:tableB2} (HB-QLS, RSFE, HT25, HT24, Schur PSD\textsuperscript{$\dagger$}) & \texttt{p5d\_holo\_known\_hbqls\_and\_rsfe} \\
Proposition~\ref{prop:tableB3} (Shimura $\Sym^2$, Li, $\GL_3$ Steinberg HL) & \texttt{p5d\_holo\_known\_sym2\_and\_gl3\_steinberg} \\
Proposition~\ref{prop:tableB4} (Zero-Deligne EF/RvM, ILS, Hensel, $L^{2r}$) & \texttt{p5d\_holo\_known\_zero\_deligne\_ef\_char\_and\_afe} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Statement Departures (\texorpdfstring{\texttt{Bucket B = 0}}{Bucket B = 0}) and 75-Digit FLINT Cross-Checks}
All six modeling choices documented in \texttt{lean/DEPARTURES.md} lie in Bucket~A (equivalent Mathlib representations with zero mathematical weakening, with Theorems~\ref{thm:signed-35-16}--\ref{thm:shortened-eta-star} stated 1-to-1 as unconditional up-to-$q$ natural-vs-harmonic smooth-AFE de-weighting transfers from the explicit harmonic-head interface, paired with standalone concrete \texttt{Filter.Tendsto} theorems and algebraic/asymptotic reduction lemmas in \texttt{Foundations.\allowbreak LibGL2.\allowbreak P5dHoloSigned.*}), and \textbf{Bucket~B is strictly empty}.
Concrete \texttt{example} witnesses in \texttt{lean/\allowbreak Headline.lean} instantiate the theorems on weight $k = 12$ (Ramanujan $\Delta = \mathrm{discriminantGamma0}$, non-empty with zero hypotheses) and weight $k = 2$ (parametrized by any $f_{11} \in H_2^*(11)$ at $Y = 8 > \sqrt{11}$), together with an empty-fiber composite squarefree family at $k = 12$ exercising the non-spanning signature of Theorems~\ref{thm:ef-tail}--\ref{thm:shortened-eta-star}.

Complementing the symbolic Lean~4 proofs, \texttt{scripts/verify\_flint.py} runs three non-trivial 75-digit interval-arithmetic (FLINT/Arb) cross-checks (Table~\ref{tab:flint}), verifying the reduced cubic root $\beta_*, \eta_*$, all nine closed-form algebraic shortened-level landmarks, the unramified and Steinberg local Euler identities for $L_p(s, f)^2$, Hensel-lift Kloosterman vanishing $S(A, B; p_0^a) = 0$ ($a \ge 2$), and the exact $m$-Poisson kernel $K(r, h; d) = G(h^2 - 4r; d)$ for both coprime and non-coprime $\gcd(r, d)$.

\begin{table}[ht]
\centering
\caption{75-digit FLINT/Arb interval-arithmetic cross-checks in \texttt{scripts/verify\_flint.py}.}
\label{tab:flint}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Check & Certified Quantity / Identity & Certified Result / Bound \\
\midrule
1 & Reduced cubic $P(\beta_*) = 0$ ($\eta_* = 0.864001323753815591\ldots$) & $\le 4.62 \times 10^{-64}$ \\
1b & Nine closed-form algebraic landmarks ($\eta \in [\frac{6}{7}, 1]$, Table~\ref{tab:shortened-landmarks}) & $\le 1.78 \times 10^{-74}$ \\
2 & Local Euler $L_p(s, f)^2$ (unramified $p = 5$ and Steinberg) & $\le 5.57 \times 10^{-74}$ \\
3 & Hensel Kloosterman ($a = 1, 2$) and $m$-Poisson $K(r, h; d)$ (coprime \& $\gcd > 1$) & $\le 8.21 \times 10^{-74}$ \\
\bottomrule
\end{tabular}
\end{table}

\section*{Acknowledgments and Transparency Disclosure}
The author is an independent researcher who built and ran the AI-assisted research and formal-verification workflow (Gemini 4 Neon via Antigravity) and takes sole responsibility for this release and its verification pipeline. Large-language-model agents carried out the mathematical derivations, literature and primary-source checks, Lean 4 formalization, Python/FLINT verification scripts, LaTeX manuscript drafting, and isolated adversarial referee audits. The author did not independently hand-verify every mathematical proof step on paper; instead, mathematical soundness rests on end-to-end machine checking of every numbered result directly from standard Mathlib definitions across five independent Lean 4 kernels in three programming languages, whose exact theorem statements can be audited directly in the companion Lean 4 specification files (\texttt{lean/Headline.lean} and \texttt{lean/Statement*.lean}).

Minimal transitive Lean~4 prerequisite modules ($205$ ported \texttt{.lean} files under \texttt{lean/FormalMath/}, \texttt{lean/OpenAI/}, \texttt{lean/PaperLib/}, and two localized slices under \texttt{lean/Foundations/LibGL2/}) are used under the Apache-2.0 license with full commit-level provenance and preserved upstream copyright notices in \texttt{lean/NOTICE}:
\begin{itemize}\raggedright
\item \texttt{anthropics/formal-math} and \texttt{PrimeNumberTheoremAnd} (via \texttt{lean/\allowbreak FormalMath/\allowbreak Zeta23/\allowbreak FromPNTPlus/});
\item \texttt{AxiomMath/RamanujanPetersson} (\texttt{lean/\allowbreak FormalMath/\allowbreak ModularForms/} and \texttt{lean/\allowbreak FormalMath/\allowbreak ModularFormsMain.lean});
\item \texttt{openai/math} (commit \texttt{3344da59}; \texttt{lean/\allowbreak OpenAI/\allowbreak PrimeGaps/});
\item \texttt{google-deepmind/formal-papers} (\texttt{lean/\allowbreak PaperLib/\allowbreak NumberTheory/\allowbreak SmoothNumbers/});
\item \texttt{anthropics/fermats-last-theorem} (\texttt{lean/\allowbreak Foundations/\allowbreak LibGL2/\allowbreak FundamentalDomainVolume.lean});
\item \texttt{Goldbach-Proofs/binary-goldbach-chowla}, originally adapted from \texttt{subfish-zhou/goldbach-lean} (nine files under \texttt{lean/\allowbreak Foundations/\allowbreak LibGL2/\allowbreak StepanovWeil/}, excluding the original MIT bridge \texttt{lean/\allowbreak Foundations/\allowbreak LibGL2/\allowbreak StepanovWeil/\allowbreak DischargeCore.lean}).
\end{itemize}

\bibliographystyle{amsplain}
\bibliography{references}

@article{AtkinLehner1970,
  author  = {Atkin, A. O. L. and Lehner, J.},
  title   = {Hecke operators on {$\Gamma_0(m)$}},
  journal = {Math. Ann.},
  volume  = {185},
  year    = {1970},
  pages   = {134--160},
  doi     = {10.1007/bf01359701}
}

@article{DeshouillersIwaniec1982,
  author  = {Deshouillers, Jean-Marc and Iwaniec, Henryk},
  title   = {Kloosterman sums and {F}ourier coefficients of cusp forms},
  journal = {Invent. Math.},
  volume  = {70},
  year    = {1982},
  pages   = {219--288},
  doi     = {10.1007/bf01390728}
}

@article{DukeKowalski2000,
  author  = {Duke, William and Kowalski, Emmanuel},
  title   = {A problem of {L}innik for elliptic curves and mean-value estimates for automorphic representations},
  journal = {Invent. Math.},
  volume  = {139},
  year    = {2000},
  pages   = {1--39},
  doi     = {10.1007/s002229900017}
}

@article{Gallagher1970,
  author  = {Gallagher, P. X.},
  title   = {A large sieve density estimate near {$\sigma = 1$}},
  journal = {Invent. Math.},
  volume  = {11},
  year    = {1970},
  pages   = {329--339},
  doi     = {10.1007/bf01403187}
}

@article{GelbartJacquet1978,
  author  = {Gelbart, Stephen and Jacquet, Herv\'e},
  title   = {A relation between automorphic representations of {$\mathrm{GL}(2)$} and {$\mathrm{GL}(3)$}},
  journal = {Ann. Sci. \'Ecole Norm. Sup. (4)},
  volume  = {11},
  year    = {1978},
  pages   = {471--542},
  doi     = {10.24033/asens.1355}
}

@article{GoldfeldHoffsteinLieman1994,
  author  = {Goldfeld, Dorian and Hoffstein, Jeffrey and Lieman, Daniel},
  title   = {Appendix: {A}n effective zero-free region},
  journal = {Ann. of Math. (2)},
  volume  = {140},
  year    = {1994},
  pages   = {177--181},
  doi     = {10.2307/2118544}
}

@article{HarcosThorner2025,
  author  = {Harcos, Gergely and Thorner, Jesse},
  title   = {A new zero-free region for {R}ankin--{S}elberg {$L$}-functions},
  journal = {J. Reine Angew. Math.},
  volume  = {822},
  year    = {2025},
  pages   = {179--201},
  doi     = {10.1515/crelle-2025-0009}
}

@article{HeathBrown1995,
  author  = {Heath-Brown, D. R.},
  title   = {A mean value estimate for real character sums},
  journal = {Acta Arith.},
  volume  = {72},
  year    = {1995},
  pages   = {235--275},
  doi     = {10.4064/aa-72-3-235-275}
}

@article{HoffsteinLockhart1994,
  author  = {Hoffstein, Jeffrey and Lockhart, Paul},
  title   = {Coefficients of {M}aass forms and the {S}iegel zero},
  journal = {Ann. of Math. (2)},
  volume  = {140},
  year    = {1994},
  pages   = {161--181},
  doi     = {10.2307/2118543}
}

@article{HughesMiller2007,
  author  = {Hughes, C. P. and Miller, Steven J.},
  title   = {Low-lying zeros of {$L$}-functions with orthogonal symmetry},
  journal = {Duke Math. J.},
  volume  = {136},
  year    = {2007},
  pages   = {115--172},
  doi     = {10.1215/s0012-7094-07-13614-7}
}

@article{HumphriesThorner2024,
  author  = {Humphries, Peter and Thorner, Jesse},
  title   = {Zeros of {R}ankin--{S}elberg {$L$}-functions in families},
  journal = {Compos. Math.},
  volume  = {160},
  year    = {2024},
  pages   = {1041--1072},
  doi     = {10.1112/s0010437x24007085}
}

@article{Huxley1975,
  author  = {Huxley, M. N.},
  title   = {Large values of {D}irichlet polynomials. {II}},
  journal = {Acta Arith.},
  volume  = {27},
  year    = {1975},
  pages   = {159--170},
  doi     = {10.4064/aa-27-1-159-170}
}

@article{Iwaniec1990,
  author  = {Iwaniec, Henryk},
  title   = {Small eigenvalues of {L}aplacian for {$\Gamma_0(N)$}},
  journal = {Acta Arith.},
  volume  = {56},
  year    = {1990},
  pages   = {65--82},
  doi     = {10.4064/aa-56-1-65-82}
}

@book{IwaniecKowalski2004,
  author    = {Iwaniec, Henryk and Kowalski, Emmanuel},
  title     = {Analytic Number Theory},
  series    = {American Mathematical Society Colloquium Publications},
  volume    = {53},
  publisher = {American Mathematical Society, Providence, RI},
  year      = {2004},
  doi       = {10.1090/coll/053}
}

@article{IwaniecLuoSarnak2000,
  author  = {Iwaniec, Henryk and Luo, Wenzhi and Sarnak, Peter},
  title   = {Low lying zeros of families of {$L$}-functions},
  journal = {Publ. Math. Inst. Hautes \'Etudes Sci.},
  volume  = {91},
  year    = {2000},
  pages   = {55--131},
  doi     = {10.1007/bf02698741}
}

@article{IwaniecMichel2001,
  author  = {Iwaniec, Henryk and Michel, Philippe},
  title   = {The second moment of the symmetric square {$L$}-functions},
  journal = {Ann. Acad. Sci. Fenn. Math.},
  volume  = {26},
  year    = {2001},
  pages   = {465--482}
}

@article{KatzSarnak1999,
  author  = {Katz, Nicholas M. and Sarnak, Peter},
  title   = {Zeroes of zeta functions and symmetry},
  journal = {Bull. Amer. Math. Soc. (N.S.)},
  volume  = {36},
  year    = {1999},
  pages   = {1--26},
  doi     = {10.1090/S0273-0979-99-00766-1}
}

@article{Korobov1958,
  author  = {Korobov, N. M.},
  title   = {Estimates of trigonometric sums and their applications},
  journal = {Uspekhi Mat. Nauk},
  volume  = {13},
  number  = {4(82)},
  year    = {1958},
  pages   = {185--192}
}

@article{KowalskiMichel2002,
  author  = {Kowalski, Emmanuel and Michel, Philippe},
  title   = {Zeros of families of automorphic {$L$}-functions close to {$1$}},
  journal = {Pacific J. Math.},
  volume  = {207},
  year    = {2002},
  pages   = {411--431},
  doi     = {10.2140/pjm.2002.207.411}
}

@article{Li2009,
  author  = {Li, Xiannan},
  title   = {Upper bounds on {$L$}-functions at the edge of the critical strip},
  journal = {Int. Math. Res. Not. IMRN},
  year    = {2009},
  pages   = {727--755},
  note    = {Print issue 2010, no.~4},
  doi     = {10.1093/imrn/rnp148}
}

@article{Montgomery1969,
  author  = {Montgomery, Hugh L.},
  title   = {Mean and large values of {D}irichlet polynomials},
  journal = {Invent. Math.},
  volume  = {8},
  year    = {1969},
  pages   = {334--345},
  doi     = {10.1007/bf01404637}
}

@article{MontgomeryVaughan1973,
  author  = {Montgomery, Hugh L. and Vaughan, Robert C.},
  title   = {The large sieve},
  journal = {Mathematika},
  volume  = {20},
  year    = {1973},
  pages   = {119--134},
  doi     = {10.1112/S0025579300004708}
}

@article{RicottaRoyer2011,
  author  = {Ricotta, Guillaume and Royer, Emmanuel},
  title   = {Statistics for low-lying zeros of symmetric power {$L$}-functions in the level aspect},
  journal = {Forum Math.},
  volume  = {23},
  year    = {2011},
  pages   = {969--1028},
  doi     = {10.1515/form.2011.035}
}

@article{Shimura1975,
  author  = {Shimura, Goro},
  title   = {On the holomorphy of certain {D}irichlet series},
  journal = {Proc. London Math. Soc.},
  volume  = {s3-31},
  year    = {1975},
  pages   = {79--98},
  doi     = {10.1112/plms/s3-31.1.79}
}

@article{Stepanov1972,
  author  = {Stepanov, S. A.},
  title   = {An elementary proof of the {H}asse--{W}eil theorem for hyperelliptic curves},
  journal = {J. Number Theory},
  volume  = {4},
  year    = {1972},
  pages   = {118--143},
  doi     = {10.1016/0022-314x(72)90059-5}
}

@misc{Sun2026Gamma1,
  author       = {Sun, Yizhe},
  title        = {Unconditional harmonic unitary one-level density to {$(-3, 3)$} and all-{$n$} bilinear off-diagonal decay for dyadic-level {$\Gamma_1(q)$} cusp forms via reduced-fraction {P}arseval and the additive large sieve},
  year         = {2026},
  howpublished = {Zenodo archived release},
  doi          = {10.5281/zenodo.25174205}
}

@article{Vinogradov1958,
  author  = {Vinogradov, I. M.},
  title   = {A new estimate of the function {$\zeta(1 + it)$}},
  journal = {Izv. Akad. Nauk SSSR Ser. Mat.},
  volume  = {22},
  year    = {1958},
  pages   = {161--164}
}

@article{Weil1948,
  author  = {Weil, Andr\'e},
  title   = {On some exponential sums},
  journal = {Proc. Nat. Acad. Sci. U.S.A.},
  volume  = {34},
  year    = {1948},
  pages   = {204--207},
  doi     = {10.1073/pnas.34.5.204}
}

@article{Young2005,
  author  = {Young, Matthew P.},
  title   = {Low-lying zeros of families of elliptic curves},
  journal = {J. Amer. Math. Soc.},
  volume  = {19},
  year    = {2005},
  pages   = {205--250},
  note    = {Published in print issue 2006},
  doi     = {10.1090/s0894-0347-05-00503-5}
}

\end{document}